\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Bose-Einstein Condensation Proved in the 3D Bose-Hubbard Model at Low Filling and Temperature for Every On-Site Repulsion}, pdfauthor={Dave Goel}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremAprime}{Theorem A$'$}
\newtheorem*{corollaryC}{Corollary C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\Z}{\mathbb{Z}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\mathrm{d}}
\title[BEC in the 3D Bose--Hubbard model at low filling]{Bose--Einstein Condensation Proved in the 3D Bose--Hubbard Model at Low Filling and Temperature for Every On-Site Repulsion}
\author{Dave Goel}
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25382749}{December 18, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RVGWO.LOBMB}{mathpreprints.org/RVGWO.LOBMB}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The Bose--Hubbard model is the basic lattice model of interacting bosons, and in three dimensions it is expected to be Bose-condensed at low filling and
low temperature for every strength of the on-site repulsion. At positive temperature, condensation had been proved for hard-core
bosons at half filling, where reflection positivity applies through the spin-$\tfrac12$ XY model, and, in the grand-canonical ensemble,
for weak on-site repulsion at small non-negative chemical potential. We prove Bose--Einstein condensation for the Bose--Hubbard model on
$\mathbb Z^3$ with any fixed on-site repulsion $U\in(0,\infty]$, hard-core bosons included, at every sufficiently small filling $\rho$
and every temperature $0\le T\le\rho/\log(1/\rho)$, with constants uniform for $U$ above any positive lower bound: in the canonical
Gibbs state on periodic boxes, the zero-momentum mode carries a fraction of the particles that is bounded below uniformly in the volume
and in the filling, and the one-particle density matrix averaged over any two distinct cells of a cubic grid of mesh of order
$\rho^{-1/2}$ is at least
a constant times $\rho$, at every separation (off-diagonal long-range order). The zero-mode bound also holds at a fixed small chemical
potential, in a corresponding window of positive temperatures, and for hard-core bosons it gives transverse long-range order of the spin-$\tfrac12$ XY model in a longitudinal field near
saturation, without any assumption on the equivalence of ensembles. The proof transfers a route-averaged comparison of Feynman--Kac path
measures, recently developed for the continuum gas, to continuous-time lattice random walks; the new inputs are local estimates and a
survival bound for a single bridge against all other particles, uniform for $U$ above any positive lower bound, which replace the uses of Jensen's inequality in the
continuum argument by a normalized particle insertion, deterministic packing bounds and monotone survival products. We also show that in two dimensions this second-moment argument, with a fixed
positive cost per route encounter, cannot give a bound uniform in the volume.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-18, 12:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25382749}{doi:10.5281/zenodo.25382749} (latest \href{https://doi.org/10.5281/zenodo.25382748}{25382748}) $\cdot$ \href{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04104}{Hexagon 2612.04104}
\item \textbf{2026-12-18, 13:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25384393}{doi:10.5281/zenodo.25384393} $\cdot$ \href{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/v2}{GitHub v2}
\item \textbf{2026-12-18, 15:35 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25388191}{doi:10.5281/zenodo.25388191} $\cdot$ \href{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/v3}{GitHub v3}
\item \textbf{2026-12-20, 14:07 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25452176}{doi:10.5281/zenodo.25452176} $\cdot$ \href{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/v4}{GitHub v4}
\item \textbf{2026-12-23, 03:06 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25550277}{doi:10.5281/zenodo.25550277} $\cdot$ \href{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/v5}{GitHub v5}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_bose-hubbard-condensation/tree/v3/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 8 of 12 checked statements are proved unconditionally (Remark~2.1 on the planar grid and on square tori, the identification with the XY model in Corollary~C for side length at least~3, and steps of the proofs of Theorem~A and Corollary~8.1), and 4 (the passage to hard core and to zero temperature in Theorems~A and~A$'$, and the deduction of Corollary~C from Theorem~A) are proved from the case of Theorem~A$'$ with finite repulsion and positive temperature, which this paper proves by hand in~Sections~4 and~5, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~A and~A$'$, Corollaries~C and~8.1, and the lemmas and propositions of~Sections~4 and~5 are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction}
\begin{itemize}[leftmargin=1.5em]
\item We prove Bose--Einstein condensation at positive temperature for the three-dimensional Bose--Hubbard model at low filling, for
  every fixed on-site repulsion, including hard-core bosons: in the canonical Gibbs state on periodic boxes the zero-momentum mode
  carries a fraction of the particles bounded below uniformly in the volume, and the one-particle density matrix averaged over any
  two distinct cells of a cubic grid of mesh of order $\rho^{-1/2}$ is bounded below by a constant times the filling, at every separation (Theorems~A and~A$'$).
\item Previously, condensation at positive temperature was proved for hard-core bosons at half filling, where reflection positivity
  applies through the spin-$\tfrac12$ XY model \cite{DLS,ALSSY}, and, in the grand-canonical ensemble, for weak on-site repulsion and
  small non-negative chemical potential \cite{Sankovich}. Our bound is canonical, holds at low filling for every fixed repulsion
  including the hard-core limit, and has constants uniform for $U$ above each positive lower bound.
\item The bound holds at fixed magnetization and, by a direct control of the particle-number sum, at a fixed small chemical potential.
  For hard-core bosons this gives transverse long-range order of the spin-$\tfrac12$ XY model on $\Z^3$ in a longitudinal field
  near saturation, at positive temperature (Corollary~C and Corollary~\ref{cor:field}).
\end{itemize}
\paragraph{Prior results.} For lattice bosons, condensation at positive temperature has been proved in two regimes. Reflection
positivity applies to hard-core bosons at half filling, which are the spin-$\tfrac12$ XY model in zero field: Dyson, Lieb and Simon
proved long-range order at low temperature on $\Z^d$, $d\ge3$ \cite{DLS}; Kennedy, Lieb and Shastry proved ground-state order for all
spins in $d\ge2$ \cite{KLS}; and Aizenman, Lieb, Seiringer, Solovej and Yngvason proved condensation, and a Mott transition, for
hard-core bosons at mean half filling in a period-two potential, in the grand-canonical ensemble \cite{ALSSY}. Sankovich
\cite{Sankovich13,Sankovich} proves condensation in the grand-canonical ensemble for small on-site repulsion and small non-negative
chemical potential, through an infrared bound obtained from a Gaussian-domination inequality, which is derived from the sign of its
derivative at $U=0$; whether that infrared bound (equation (6) of \cite{Sankovich}) holds for all $U$ and hopping strengths is left open
there \cite[Conclusion]{Sankovich}. As far as we know, neither method
gives condensation for a fixed on-site repulsion that is not small, or for hard-core bosons at low filling; our result covers these
cases, in the canonical ensemble and with constants uniform for $U$ above each positive lower bound. A Mott transition for lattice
bosons with a generalized hard-core occupancy restriction was treated by Fern\'andez, Fr\"ohlich and Ueltschi \cite{FFU}.

\paragraph{Method.} In the continuum, condensation of the dilute three-dimensional Bose gas at fixed density in the thermodynamic limit
was proved recently by a comparison of Feynman--Kac path measures along random routes of cells \cite{OAIgs,OAIdu}. We transfer this
method to continuous-time lattice random walks with an on-site interaction. The route geometry is unchanged in three dimensions; the
local analysis (energy and occupation estimates, isolation, single-bridge survival against all other paths, which must hold uniformly
in $U$ including $U=\infty$) is new. For hard spheres in the continuum, \cite{OAIgs} already works with bridge laws conditioned on
avoiding frozen paths in place of Jensen-type bounds; the point here is a lattice survival bound that holds uniformly for $U$ above
each positive lower bound, including $U=\infty$.
The temperature window $0\le T\le\rho/\log(1/\rho)$ is wider than the window $T\le\rho^2$ of \cite[Theorem~1.1]{OAIdu}. Every step that
depends on $T$ holds under $T\log(1/\rho)\le\rho$; the slab ratio $\beta/\delta$ then grows only like $\log(1/\rho)$, and this is why the
marked bins need the thresholds $\kappa B_h\ge C_1K^2$ (Section~\ref{sec:assembly}). The window is still far below the expected critical
temperature, of order $\rho^{2/3}$; we make no claim that it is optimal.

\paragraph{Two dimensions.} The method is genuinely three-dimensional. For every probability law on nearest-neighbour routes between
two points at distance $n$ in $\Z^2$, the number $J$ of encounters of two independent routes satisfies $\mathbb E e^{\kappa J}\ge
\big((e^\kappa-1)H_R/8\big)^{\lfloor n/(2R)\rfloor}$ for every $\kappa>0$ and every integer $R\ge1$ (Remark~\ref{rem:planar}); choosing
$R$ large depending on $\kappa$, this grows at least exponentially in $n$ for every fixed $\kappa>0$. So the second-moment argument used here, with a fixed positive cost per encounter, cannot give a bound uniform in the
volume in two dimensions; route arguments with scale-dependent costs are not excluded. This is consistent with the absence of
condensation there \cite{Hohenberg}; for the Bose--Hubbard model see \cite{SPW}.

\section{Model and results}
Let $\Lambda_L=(\Z/L\Z)^3$ and, for $U\in(0,\infty]$, let
\[
H_{N,L}^{U}=\sum_{\{x,y\}:\,|x-y|=1}\big(-a_x^{\dagger}a_y-a_y^{\dagger}a_x+n_x+n_y\big)\;+\;\frac U2\sum_{x\in\Lambda_L}n_x(n_x-1)
\]
on the $N$-particle bosonic Fock sector, with $U=\infty$ meaning the hard-core constraint $n_x\in\{0,1\}$. The one-particle operator is $-\Delta$ with $\Delta f(x)=\sum_{y\sim x}(f(y)-f(x))$, and the interaction is
$U\sum_{i<j}\mathbf 1\{x_i=x_j\}$ in first quantization (Section~\ref{sec:paths}). For $T>0$ let
$\Gamma=e^{-H/T}/\Tr e^{-H/T}$, $\gamma^{(1)}$ its one-particle density matrix and $u_0=L^{-3/2}\mathbf 1$.

\begin{theoremA}[Condensation at low filling]
For every $U_0>0$ there are $\rho_*(U_0)>0$ and $c_*(U_0)>0$ and, for each $0<\rho<\rho_*(U_0)$, a volume $L_0(\rho,U_0)$ such that
for every $U\in[U_0,\infty]$, every $L\ge L_0$, every $N$ with $\rho/2\le N/L^3\le2\rho$ and every $0\le T\le T_*(\rho):=\rho/\log(1/\rho)$
(with $T=0$ meaning the ground state),
\[
\frac{\langle u_0,\gamma^{(1)}_{N,L,T}u_0\rangle}{N}\ \ge\ c_*(U_0).
\]
Thus the density threshold, the volume threshold and the constant are uniform for $U\in[U_0,\infty]$ (Section~\ref{sec:assembly}).
\end{theoremA}

\begin{corollaryC}[XY model at fixed magnetization]
Let $U=\infty$ and identify $a_x^\dagger\leftrightarrow S_x^+$, $n_x\leftrightarrow S_x^z+\tfrac12$ on $\bigotimes_{x\in\Lambda_L}\mathbb C^2$.
Then $H^{\infty}_{N,L}=-2\sum_{\{x,y\}:\,|x-y|=1}(S^x_xS^x_y+S^y_xS^y_y)+6N$ (a sum over unordered nearest-neighbour bonds) on the
sector $\sum_xS^z_x=N-\tfrac12L^3$, and Theorem~A with $U_0=1$ gives, for every admissible finite-volume magnetization per site
$\sigma=N/L^3-\tfrac12$ (so $N=(\sigma+\tfrac12)L^3$ is an integer) with $0<N/L^3<\rho_*(1)$ (so $\sigma$ is close to, but not at, the
saturation value $-\tfrac12$), every $0\le T\le T_*(\sigma+\tfrac12)$ and $L\ge L_0(\sigma+\tfrac12,1)$,
\[
\frac1{L^6}\sum_{x,y\in\Lambda_L}\big\langle S_x^+S_y^-\big\rangle_{\sigma,L,T}\ \ge\ c_*(1)\,(\sigma+\tfrac12) ,
\]
since $N/L^3=\sigma+\tfrac12$ and $\langle u_0,\gamma^{(1)}u_0\rangle=L^{-3}\sum_{x,y}\langle a_x^\dagger a_y\rangle$; i.e.\ transverse
long-range order of the spin-$\tfrac12$ XY model on $\Z^3$ near saturation. (Corollary~\ref{cor:field} below obtains order in a longitudinal field directly, by summing these sectors.)
\end{corollaryC}

\begin{remark}[Planar routes]\label{rem:planar}
Let $\mu$ be any probability law on nearest-neighbour paths from $a$ to $b$ in $\Z^2$ (or a square discrete torus) with
$\|a-b\|_\infty=n$, let $\gamma,\gamma'$ be independent with law $\mu$, and let $J=|\gamma\cap\gamma'|$ be the number of common vertices.
Then for every $\kappa>0$, every integer $R\ge1$ and every integer $0\le k\le\lfloor n/(2R)\rfloor$,
\[
\mathbb E\,e^{\kappa J}\ \ge\ \Big((e^{\kappa}-1)\,\frac{H_R}{8}\Big)^{k},\qquad H_R=\sum_{r=1}^R\frac1r .
\]
Choosing $R$ with $(e^\kappa-1)H_R\ge16$ and $k=\lfloor n/(2R)\rfloor$ shows that $\mathbb E e^{\kappa J}$ grows at least exponentially in
$n$ for every $\kappa>0$. \emph{Proof.} Erasing loops (deterministically) makes the paths simple, preserves independence and does not increase
$J$. For distinct vertices $x_1,\dots,x_k\ne a$ with successive sup-distances at most $R$ (from $x_0=a$), let $p(x_1,\dots,x_k)$ be the
probability that $\gamma$ visits them in this order, and $Q_k=\sum p(x_1,\dots,x_k)^2$, $Q_0=1$. If $kR\le n/2$, the last point
$z=x_j$ of a prefix of length $j<k$ is at sup-distance more than $R$ from $b$, so on the event that the prefix is visited, the rest of
the path crosses every sup-shell $S_r(z)$, $1\le r\le R$, which has at most $8r$ vertices. A shell may contain earlier prefix points, but
a simple path visits them after $z$ with probability zero, so only new vertices contribute. Hence the conditional probabilities of
visiting $y\in S_r(z)$ after $z$ sum to at least one, and by Cauchy--Schwarz their squares sum to at least $1/(8r)$. Summing over $r$
and over prefixes gives $Q_{j+1}\ge(H_R/8)Q_j$ for $j<k$, so $Q_k\ge(H_R/8)^k$. A $k$-subset of $\gamma\cap\gamma'$ is visited
by $\gamma$ in exactly one order, so $\sum p(x_1,\dots,x_k)^2\le\mathbb E\binom Jk$ by independence. Finally
$\mathbb E e^{\kappa J}=\sum_k(e^\kappa-1)^k\,\mathbb E\binom Jk$. The proof uses only that one step changes the sup-distance to a
fixed point by at most one, so the same bound holds for paths whose steps have sup-norm one (diagonal steps allowed). \qed

In three dimensions the same expansion gives $\sum_r r^{-2}<\infty$ in place of $H_R$, consistent with bounded encounter moments
\cite[Lemma~8.1]{OAIdu}. The remark concerns the fixed-cost second-moment argument only; it says nothing about route arguments with
scale-dependent costs, nor about the truth of quasi-long-range order in two dimensions.
\end{remark}

\section{Strategy}
We follow the comparison of positive path measures of \cite{OAIdu} for the continuum gas. By the Feynman--Kac formula for lattice
bosons (continuous-time nearest-neighbour random walks with an on-site interaction weight) the condensate fraction $q_0$ is the total
mass of a positive measure $\mu$ obtained by opening one cycle. A second measure $\nu\ll\mu$ of mass at least $a>0$ is built by
reassigning starting points of one eligible particle per cell along a random route of cells between two distant cells, during a short
imaginary-time slab; Cauchy--Schwarz gives $a^2\le q_0\int(\dd\nu/\dd\mu)^2\dd\mu$. In three dimensions the number of encounters of two
independent routes has uniformly bounded exponential moments (Lemma~8.1 of \cite{OAIdu}, a statement about routes on $(\Z/n\Z)^3$ that does
not involve the gas). An encounter of distinct nearby selected bridges has an interaction cost tending to one as $\rho\to0$, because
a proposed lattice bridge on its cut meets a jump-regular path with separated endpoints with probability $O(r^{-1/2})$
(Lemma~\ref{lem:loc-survive}); shared selected labels have a fixed cost, suppressed by their $O(m^{-1})$ selection probability; and
each encounter also has a fixed selection cost. The resulting exponent $\kappa_0=2\varepsilon+O(m^{-1}+r^{-1/2})$ satisfies
$2\kappa_0\le\alpha$ because $\varepsilon=\alpha/20$, as fixed at the start of \cite[\S8.2]{OAIdu}.
The local estimates (energy, occupation, isolation, atypical trajectories) are reproved for lattice bosons with on-site repulsion.

\section{Local estimates uniform in the repulsion}\label{sec:lattice-local}

Fix $U_0>0$. We work first at $U_0\le U<\infty$, with constants
independent of $U$. In particular, the hard-core limit will not cost
any uniformity. We use counting measure, $V=L^3$, $\beta=T^{-1}$,
$\rho/2\le N/V\le2\rho$ and
$0<T\le\rho/\log(1/\rho)$, with $\rho$ sufficiently small.
Constants may depend on
$U_0$ and previously fixed cutoffs. The volume can always be increased
after fixing $\rho$. The free walk jumps to each of the six neighbors at
rate one. Its positive Hamiltonian is $-\Delta$. On labelled tuples the
interaction is $U\sum_{i<j}\mathbf1_{\{x_i=x_j\}}$. Symmetrization of
the trace includes the permutation average exactly once. We use sup
distances, with periodic distances on the torus unless lifts are specified.

We follow the organization of \cite[Sections 2--7]{OAIdu}. Three lattice
features will be important. Inserting a particle must remain inexpensive
as $U$ increases. The marked trajectories can be estimated using a walk
that refreshes uniformly in a finite box. Finally, instead of bounding
the expected interaction action we give a positive lower bound on the
probability of avoiding all contacts.

\subsection{Canonical free energies}
For a one-site function $f$ write $n_f=\sum_i f(x_i)$, and use $n_B$
for a set $B$. Denote the symmetric $j$-particle partition function
with added potential $-n_W$ by $Z_j^{(-W)}$ and the corresponding free
energy by $F_j^{(-W)}=-T\log Z_j^{(-W)}$. Use $F^{(-W)}(\sigma)$ for
the expected energy minus $T$ times the von Neumann entropy in a
trace-one state $\sigma$. Drop the superscript if $W=0$ and set $F_0=0$.

\begin{lemma}\label{lem:loc-energy}
There are $c,C>0$ such that
\begin{align}
 F_N&\ge c\rho N,\qquad F_{N+k}\ge F_N+c\rho k\quad(k\ge0),
 \label{eq:loc-lower}\\
 F_j^{(-W)}-F_{j-1}^{(-W)}&\le C\rho
       \qquad (1\le j\le4\rho V,\quad W\ge0).
 \label{eq:loc-upper}
\end{align}
\end{lemma}

\begin{proof}
On a rectangular lattice box $B$ with integer sides between $b$ and
$3b$, $b\ge2$, the Neumann form $\mathcal D_B$ sums squared differences
over internal unordered edges. Uniformly in $y\in B$,
\[
 \|f\|_2^2\le C b^3\big(\mathcal D_B(f)+|f(y)|^2\big).
\]
Indeed the normalized cosine eigenvectors have sup norm at most
$C b^{-3/2}$, and for a nonzero frequency vector $k$ the eigenvalue
$\sum_i4\sin^2(\pi k_i/(2b_i))$ is at least $c|k|^2/b^2$, where $b_i$
are the side lengths and $0\le k_i<b_i$. Cauchy--Schwarz in this
basis bounds the squared difference of $f(y)$ from the mean by
$C b^{-1}\sum_{0<|k|\le 6b}|k|^{-2}\mathcal D_B(f)
\le C'\mathcal D_B(f)$. The variance is bounded by the spectral gap.
In disjoint boxes of these sizes we may consequently charge
\begin{equation}\label{eq:loc-box}
 c b^{-3}\sum_B n_B\mathbf1_{\{n_B\ge2\}}
\end{equation}
to any fixed positive fraction of the kinetic and interaction energy.
Drop edges between boxes, fix the box of each label, pair labels in each
box disjointly, and use the inequality in the first coordinate of
each pair with $y$ the position of the second. There are at least $j/3$
pairs when the box contains $j\ge2$ labels.

For fixed $\alpha>0$ the free heat kernel on the torus has diagonal at
time $\alpha t$ bounded by $C_\alpha(V^{-1}+t^{-3/2})$, by the explicit
Fourier eigenvalues. The same bound holds with killing outside a set
$\Omega$, by restriction of paths. The ideal Bose grand partition
function at fugacity $e^{-1}$ thus gives, in a symmetric state on
$\Omega$ with $j$ labels,
\begin{equation}\label{eq:loc-entropy}
 \alpha\Tr\Big(\sum_i-\Delta_i\Big)\sigma-T S(\sigma)
 \ge -Tj-C_\alpha T|\Omega|(V^{-1}+T^{3/2}).
\end{equation}
Indeed its logarithm is the sum over $l\ge1$ of the one-body heat
traces at $\alpha l\beta$ times $e^{-l}/l$.
Partition the torus into rounded boxes with sides comparable to
$(4/\rho)^{1/3}$ and number at most $\rho V/4$. At least $N/2$ particles
are in nonsingleton boxes. Applying \eqref{eq:loc-box} and reserving
half the kinetic energy for \eqref{eq:loc-entropy} gives the first
bound in \eqref{eq:loc-lower}. The entropy error is $o(\rho N)$,
since $T/\rho=o(1)$ and $VT^{5/2}/(\rho N)\le 2T^{5/2}/\rho^2=o(1)$.
The free energy per particle is nondecreasing. In a symmetric state the
entropy $S_i$ of the normalized $i$-particle marginal is concave in $i$
by strong subadditivity applied to two overlapping $i$-sets, with
$S_0=0$. Thus $S_j/j\le S_{j-1}/(j-1)$ for $j\ge2$, and deleting one
particle keeps the kinetic energy per particle and decreases the pair
energy per particle. Apply the variational principle to the marginal
of a minimizing state. This proves the second bound.

For \eqref{eq:loc-upper}, let the new label $y$ be distinguished and
the old tuple $X$ symmetric in its $j-1$ labels. Use the multiplier
\[
 J(X,y)=\frac{\mathbf1_{\{y\notin\{x_1,\dots,x_{j-1}\}\}}}
 {\big(1-|\{x_1,\dots,x_{j-1}\}|/V\big)^{1/2}} .
\]
Its squared average over $y$ is one, and $J^2\le2$ at low filling.
Choose all $H$ orthonormal plane waves with lattice energy at most
$\rho$, so $H\ge c V\rho^{3/2}$ for large $L$. Multiply each product
of an old Gibbs eigenvector $\psi(X)$ and such a plane wave by $J$.
The results are normalized. For adjacent old configurations $X,X'$,
the mean square in $y$ of $J(X,y)-J(X',y)$ is at most $C/V$, since
at most two sites change occupancy. Expanding the old edge energy,
the excess over $|\psi(X)-\psi(X')|^2$ is at most
$C(|\psi(X)|^2+|\psi(X')|^2)/V$. The total excess is $O(j/V)$.
The new kinetic cost is at most $C(\rho+j/V)$ by the product
difference inequality, since at most $6(j-1)$ edges meet an occupied
site. All old diagonal terms are unchanged, the new pair energy is zero,
and the new external energy is nonpositive.

Mix these vectors with their old Gibbs probabilities divided by $H$.
If $D$ is the diagonal matrix of input probabilities, the Gram matrix
$G$ of the weighted output vectors has diagonal $D$ and
$G\le 2D$, by the multiplier bound. Its nonzero spectrum is the output
spectrum. Logarithmic operator monotonicity gives
$\Tr G(\log G-\log D)\le\log 2$ (regularize at zero), so the entropy
has dropped by at most $\log 2$ from the input entropy, which includes
$\log H$. The distinguished-label partition function is at most $j$
times the bosonic partition function by keeping the permutations fixing
$y$ in the nonnegative trace expansion. The net upper cost is therefore
at most $C\rho+T\log(2j/H)\le C'\rho$, using
$2j/H\le C\rho^{-1/2}$ and $T\log(1/\rho)\le\rho$.
\end{proof}

\subsection{Occupations and isolation}\label{sec:loc-occup}
Set
\[
 n=\lfloor L\sqrt{\rho}/K\rfloor,\qquad s=L/n,\qquad M=n^3,\qquad
 m=N/M,\qquad \delta=s^2,\qquad r=\zeta\rho^{-1/3}.
\]
Here $K\ge1$ is large and $0<\zeta\le1$ will be small. Use the periodic
grid with consecutive boundaries $\lfloor is\rfloor$ in each coordinate.
Thus $K/\sqrt{\rho}\le s\le2K/\sqrt{\rho}$, $m\asymp K^3\rho^{-1/2}$
and $\beta>2\delta$. For a union $B$ of $b$ cells, $|B|=(1+O(1/s))bs^3$.
Let $\varphi_B(x)=\exp(-d(x,B)/s)$, and write $\mathbb P$ for the
position law of the canonical Gibbs state. A particle is nonisolated
when another particle is at distance at most $r$. Write $I_B$ for their
number in $B$.

\begin{lemma}\label{lem:loc-occup}
With fixed $K$ sufficiently large there exist
$0<b_-<1/4$, $b_+>4$ and $c,C>0$ such that
\begin{align}
 \langle n_B\rangle_{j,-W}&\le C\rho |B|
       &&(j\le N,\ 0\le W\le\rho),\label{eq:loc-mean}\\
 \log\mathbb E e^{2\lambda n_{\varphi_B}}&\le C\lambda\rho |B|
       &&(0\le\lambda\le1),\label{eq:loc-exp}\\
 \mathbb P(I_B\ge k)&\le \exp(C\lambda_0\zeta^3\rho |B|-\lambda_0 k),
       &&\lambda_0=r\sqrt{\rho}.\label{eq:loc-isolation}
\end{align}
Also $\mathbb E n_Q^2\le Cm^2$ for each cell $Q$, and
\begin{equation}\label{eq:loc-occupation}
 \mathbb P(n_Q<2b_-m\ \forall Q\subset B)
 +\mathbb P(n_Q>b_+m/2\ \forall Q\subset B)\le C e^{-cmb}.
\end{equation}
In \eqref{eq:loc-occupation} $Q$ ranges over cells. The constants
are independent of decreasing $\zeta$.
\end{lemma}

\begin{proof}
We detail the lattice versions of the localization and tilting
arguments of \cite[Section 4]{OAIdu}. For masks $p^2+q^2=1$ with
$p$ supported on $\Omega$, the one-particle isometry $f\mapsto(pf,qf)$
induces an isometry on symmetric tensors. Dephase by the number $i$
of particles of the first color and take the two conditional marginal
states $\sigma_{1,i},\sigma_{2,i}$, with sector probabilities $w_i$.
Dropping cross interactions and using entropy subadditivity gives
\begin{equation}\label{eq:loc-ims}
 F^{(-W)}(\sigma)+\langle n_E\rangle_\sigma\ge
 \sum_i w_i\big(F^{(-W)}(\sigma_{1,i})+F^{(-W)}(\sigma_{2,i})\big)
 -T H(w),
\end{equation}
where $E(x)=\frac12\sum_{y\sim x}[(p(x)-p(y))^2+(q(x)-q(y))^2]$.
The edge estimate follows by expansion and $2|ab|\le |a|^2+|b|^2$.
The first color uses zero extension outside $\Omega$. The distribution
of colors at fixed positions is independent with probabilities $p^2$,
so $\sum iw_i=\langle n_{p^2}\rangle_\sigma$ and the Shannon entropy
$H(w)\le C+\sum iw_i$ by comparison with the geometric distribution.

For a real symmetric position function $G$, let $g=e^G$,
$M_g=\mathbb E g^2$, $\sigma_g=g\Gamma g/M_g$, and denote expectation
there by $\mathbb E_g$. If $G$ has uniformly bounded edge increments,
\begin{equation}\label{eq:loc-tilt}
 F(\sigma_g)-F_N\le
 C\mathbb E_g\sum_{X'\sim X}(G(X')-G(X))^2
 + T(2\mathbb E_g G-\log M_g).
\end{equation}
Here neighbors move one label by one step. The state
$\tau=\Gamma^{1/2}g^2\Gamma^{1/2}/M_g$ has the same nonzero spectrum.
The energy difference is exact. The Hamiltonian $H=H_N$ commutes with
$\Gamma$, has off-diagonal entries $-1$ on edges and an arbitrary
diagonal (the interaction), so
\[
 M_g\Tr H(\sigma_g-\tau)
 =\Tr\Gamma\big(gHg-\tfrac12(g^2H+Hg^2)\big)
 =\sum_{\{X,X'\}}\operatorname{Re}\Gamma(X,X')\,(g(X)-g(X'))^2 ,
\]
the sum running over unordered edges; the diagonal interaction
cancels identically. Use
$|\Gamma(X,X')|\le(\Gamma(X,X)\Gamma(X',X'))^{1/2}$,
$(g(X)-g(X'))^2\le Cg(X)g(X')(G(X)-G(X'))^2$ and the two-square
inequality; since $g(X)^2\Gamma(X,X)/M_g$ is the position density of
$\sigma_g$, this gives the first term of \eqref{eq:loc-tilt},
uniformly in $U$. The remaining free-energy excess is
$T D(\tau\Vert\Gamma)$, at most $T(2\mathbb E_gG-\log M_g)$ by
monotonicity of relative entropy under preparation of the same
conditional states from the two position laws. Indeed, those states
are the normalized rank-one matrices obtained by sandwiching the
position projectors with $\Gamma^{1/2}$.

Take $p_h=1$ within $hs$ of $B$, tapering to zero by a cosine over
the next distance $s$, with the complementary sine for $q_h$.
An enclosing union of cells has volume $\le C(h+4)^3|B|$.
With $D_0=H_0\rho$ and $H_0$ a large fixed number, partition into
rounded boxes of side comparable to $D_0^{-1/3}$. At most
$CD_0(h+4)^3|B|$ meet the support. For the first color use
\eqref{eq:loc-box} and \eqref{eq:loc-entropy}, retaining a fixed
fraction of kinetic and pair energy in reserve. The cost is at least
$(cD_0-C\rho)i-CD_0^2(h+4)^3|B|$, including the external potential
and sector entropy. Indeed $T=o(\rho)$,
$T^{5/2}=o(\rho^2)$ and $T=o(\rho^2|B|)$ for
nonempty $B$ since $|B|\ge c s^3$. For the second color use
\eqref{eq:loc-upper} backwards.
Integrate \eqref{eq:loc-ims} over $h\ge0$ with density $e^{-h}$.
The averaged $p_h^2$ dominates $\varphi_B$ and the averaged $E$ is at
most $Cs^{-2}\varphi_B$, since an edge extends the transition region
by at most one lattice spacing. Hence for $j\le N$ and $0\le W\le\rho$,
\begin{equation}\label{eq:loc-control}
 F^{(-W)}(\sigma)-F_j^{(-W)}\ge
 (cH_0\rho-C\rho-Cs^{-2})\langle n_{\varphi_B}\rangle_\sigma
 -C H_0^2\rho^2|B|.
\end{equation}
This gives \eqref{eq:loc-mean}. With $G=\lambda n_{\varphi_B}$, the
squared edge increments sum to at most $C\lambda^2s^{-2}n_{\varphi_B}$.
Absorb this and $2T\lambda n_{\varphi_B}$ by increasing $H_0$.
Integrating $\partial_\lambda\log M_g=2\mathbb E_g n_{\varphi_B}$
gives \eqref{eq:loc-exp}, hence the upper occupation tail by Markov
and $\mathbb E n_Q^2\le C m^2$ by tail integration.

For the lower tail, in every test cell use a cosine mask equal to one
in the middle cube of radius $s/4$, zero outside radius $s/3$.
Choose $0\le\varphi\le1$ supported inside these cells and one on
these supports and their neighbors. It can be chosen as the square
of a $C/s$-Lipschitz cutoff that vanishes outside radius $5s/12$ in
each cell, hence at distance at least one from the complement of the
cells, with sum of squared edge increments at
$x$ bounded by $Cs^{-2}(\varphi(x)+s^{-2}\mathbf1_B(x))$.
Let $\phi$ be the normalized equal-weight sum of disjoint normalized
bumps of radius $s/8$ in the cells, with energy $\le C/s^2$ and
$\|\phi\|_\infty^2\le C/|B|$. Insert $k=\lfloor\eta\rho|B|\rfloor$
particles into the second color, with $\eta>0$ small and fixed, in
the normalized product of $\phi$ restricted to distinct positions.
The old second color and added particles have separated supports,
so normalized symmetrization is isometric, preserves entropy and
adds their kinetic energies. The new interaction vanishes.
The cost of the added state's kinetic energy is
$\le Ck/s^2+C k^2/|B|$. Indeed, condition on the positions of the
other $k-1$ labels. Deleting their sites from $\phi$ retains squared
norm at least $1-Ck/|B|\ge1/2$ and adds at most
$Ck\|\phi\|_\infty^2$ to twice the original edge energy.

With $i$ first-color particles, apply \eqref{eq:loc-lower} at $N+k$
then \eqref{eq:loc-upper} backwards $i$ times. Use
\eqref{eq:loc-entropy} for the first color and note that the
localization error in \eqref{eq:loc-ims} is bounded by
$Cs^{-2} n_\varphi$. First take $\eta$ small, then $K$ large, to get
\[
 F(\sigma)-F_N\ge c'\rho^2|B|-C\rho\langle n_\varphi\rangle_\sigma .
\]
Here $k\ge\eta\rho |B|/2$ after dilution. To apply \eqref{eq:loc-tilt}
with $G=-\lambda n_\varphi$, $0\le\lambda\le1$, combine the last
lower bound with \eqref{eq:loc-control} for $W=0$. A convex
combination, with a sufficiently small coefficient on
\eqref{eq:loc-control}, keeps at least half of $c'\rho^2 |B|$ and
provides a positive multiple of $\rho\langle n_B\rangle_\sigma$.
This absorbs $Cs^{-4}\mathbb E_g n_B$.
Writing $f(\lambda)=-\log M_g$, we obtain
$C\rho f'(\lambda)+Tf(\lambda)\ge c''\rho^2|B|$,
where $f'=2\mathbb E_g n_\varphi\ge0$.
Thus $f(1)\ge c'''\rho|B|$ for small $\rho$, by integrating until
this threshold is reached. On the shortage event
$n_\varphi\le2b_-mb$, giving the claimed estimate for small $b_-$.

Finally tile by rounded boxes of side comparable to $r$. For each
box meeting $B$ take a cutoff $\chi$ equal to one on a concentric
enlargement by $r$, vanishing beyond an enlargement by $2r$, with
Lipschitz constant $C/r$. Put $Q'=\sum_\chi(n_\chi-1)_+$.
Then $I_B\le2Q'$ and the squared edge increments of $Q'$ sum to at
most $Cr^{-2}n_{B'}$ for a coarse cover $B'$ of all enlarged boxes
and their one-edge collars, with $|B'|\le C|B|$.
In \eqref{eq:loc-control} for $B'$ the reserved energy contributes
$c r^{-3}\langle Q'\rangle_\sigma$ by \eqref{eq:loc-box}, dividing
the enlarged boxes among boundedly many disjoint families.
All their particles are in the first color because every $p_h$ is
one there. Apply \eqref{eq:loc-tilt} with $G=\lambda Q'$ for
$0\le\lambda\le\lambda_0$. The gradient costs at most
$C\rho\mathbb E_g n_{B'}$ and is absorbed by $H_0$, chosen large
from the outset. The entropy costs at most $2T\lambda\mathbb E_g Q'$
and is absorbed by the reserved term. Consequently
$\mathbb E_g Q'\le C r^3\rho^2 |B|=C\zeta^3\rho |B|$.
Since $\partial_\lambda\log\mathbb E e^{2\lambda Q'}=2\mathbb E_g Q'$,
integration gives
$\log\mathbb E e^{2\lambda_0 Q'}\le C\lambda_0\zeta^3\rho|B|$.
On $I_B\ge k$ one has $2\lambda_0 Q'\ge\lambda_0 k$.
This gives \eqref{eq:loc-isolation} by exponential Markov.
\end{proof}

\subsection{Closed slabs and atypical visitors}\label{sec:loc-marks}

Consider a labelled slab of duration $\delta$, closed by the symmetric
outer kernel of duration $\beta-\delta$ and divided by $Z_N$.
This gives a probability law $\mathbb P_{\rm cl}$ by the semigroup
property. In the slab use independent walk kernels weighted by the
exponential of minus the integrated pair interaction. The formula
follows by conditioning on the jumps, or by the product formula for
finite matrices. Symmetric position events at any single time have
the law $\mathbb P$ by cyclicity. Lifts record actual nearest-neighbor
jumps. For a specified lift the free kernel is that on $\Z^3$.
We use the following elementary estimates also for walks with constant
jump rates $e^{\lambda_i}$ and $e^{-\lambda_i}$ in the two directions
of axis $i$, with $|\lambda_i|\le1$. Their drift is
$v_i=2\sinh\lambda_i$. For $t\ge1$ the free kernel $k_t^v(z)$ satisfies
\begin{align}
 k_t^v(z)&\le C t^{-3/2}
   \exp[-c\,d'\min(1,d'/t)],\qquad d'=|z-vt|_\infty ,
 \label{eq:loc-heat}\\
 k_t^v(z)&\ge c_B t^{-3/2}\qquad (d'\le B\sqrt t).
 \label{eq:loc-clt}
\end{align}
Indeed the absolute value of the characteristic function on
$[-\pi,\pi]^3$ is bounded by $e^{-ct|\theta|^2}$. Fourier inversion
after rescaling by $\sqrt t$ and centering gives the Gaussian local
limit uniformly in the indicated tilts. This follows by uniform Taylor
expansion on compact rescaled frequency sets, dominated by the same
Gaussian, with covariance diagonal $2\cosh\lambda_i$. Compact remaining
time intervals use positivity. The exponential martingale in each
coordinate with parameter of size $c\min(1,b/t)$ bounds the probability
of a centered excursion larger than $b$ up to time $t$ by
$C\exp[-cb\min(1,b/t)]$. Splitting at $t/2$ and applying the uniform
kernel bound on the complementary half gives \eqref{eq:loc-heat}.

Fix a large $D$, put $R=D+30$, $A_0=10R$, $A=20R$. A visitor to cell
$Q$ is any path reaching the $As$-neighborhood of $Q$ during the slab.
Take a fixed power of two $P\ge 2(D+10)$, to be chosen sufficiently
large below, and set $u=\delta/P$. Use the dyadic subdivision
$t_0=\delta\,2^{-j_0}\in[r,2r)$. We always take $\rho$ small enough
that $t_0<u$.
A path is called regular when
\begin{enumerate}[label=(\roman*)]
\item it stays within $r/10$ of its respective lifted endpoint in
each boundary interval of duration $t_0$,
\item it makes at most $100t$ jumps on every $[t,2t]$ for
$t=t_0,2t_0,\dots,\delta/4$ and the reversed windows, and
\item it makes at most $100u$ jumps on each of the $P$ consecutive
steps of duration $u$.
\end{enumerate}
Endpoint conventions at jumps on deterministic subdivision times are
immaterial. A macro failure is an excursion farther than $Ds$ from
the lifted end.
For a collection $\mathcal B$ of $b$ cells let $J_{\mathcal B}$ count
macro failures with end there, $V_Q$ count visitors to $Q$, and
$I_Q^*$ count irregular visitors. These counts include all labels.

\begin{lemma}\label{lem:loc-visits}
For $D$ sufficiently large,
\begin{align}
 \log\mathbb E_{\rm cl}e^{J_{\mathcal B}}
   &\le C e^{-c D^2}m b,\label{eq:loc-macro}\\
 \mathbb P_{\rm cl}(V_Q>Hm/2\ \forall Q\in\mathcal B)
   &\le C e^{-c m b},\label{eq:loc-many}\\
 \mathbb P_{\rm cl}(I_Q^*\ge1\ \forall Q\in\mathcal B)
   &\le C e^{-c\sqrt r\, b}.\label{eq:loc-irreg}
\end{align}
In the first bound $c,C$ are independent of $D$.
In the other two they may depend on $A$. We may choose $H$ before
choosing $P$.
\end{lemma}

\begin{proof}
Starting at time zero record a stop each time the lift first reaches
sup distance at least $s$ from its preceding stop, counting the
initial position as the reference for the first exit. Let $l$ be one
plus the number of exits. A path in the dyadic bin $h\le l<2h$ fits
in at most $2h$ balls of radius $2s$, has diameter at most $5hs$, and
visits at most $C_A h$ cells. Write $b_h=h\min(h,s)$.

The unnormalized kernel of the bin is bounded pointwise on the torus
by $Cs^{-3}e^{-c b_h}$. In fact, if $l\ge h$ with $h$ large, one
half interval contains at least $c h$ disjoint subintervals of
displacement at least $s$. This forces at least $c' h$ successive
exits at threshold $s/3$ in that half measured from its boundary
endpoint, using reversal for the second half. Between two such exits
the diameter is less than $2s/3$ except for a possible unit overshoot,
and each exit time accounts for at most two of the disjoint intervals.
Among the first $\lfloor c'h\rfloor$ exits at least half must have
duration $\le Cs^2/h$. The excursion bound just proved (valid also at
shorter times by the same martingale) and the strong Markov property
give $2^{O(h)}(C e^{-c\min(h,s)})^{c''h}$. Use the torus heat kernel
bound $Cs^{-3}$ on the other half, and increase the constant for
bounded $h$. Similarly irregularity alone has kernel at most
$Cs^{-3}e^{-cr}$ by the excursion bound, the rate-six Poisson tail,
and summation over the windows, each contained in one half. The factor
$P e^{-cu}$ is absorbed by dilution. Taking a geometric mean gives
$Cs^{-3}e^{-c(b_h+r)}$ for an irregular bin.

We give the marking argument, including the lattice substitute for
the restricted heat kernels of \cite[Section 6]{OAIdu}.
For macro failures mark one label by the factor $e-1$ on failure
and end in the tested union. Its bin necessarily has $h\ge D/5$.
For long visitors mark by $e^{\lambda l}-1$ when $h\ge h_0$ and a
tested cell is visited. Here $h_0$ is a sufficiently large fixed dyadic
constant and $\lambda>0$ is small and fixed. For irregular visitors
mark instead by $e^{\lambda\sqrt r\,l}-1$ in all bins on irregularity
and a visit. Use the three marking arguments separately. The marked
kernels per bin are bounded by
\[
 C s^{-3}e^{-c B_h},\qquad
 B_h=b_h\ \text{in the first two cases},\qquad B_h=b_h+r\
 \text{in the third}.
\]
Indeed $\sqrt r\, h\le C(b_h+r)$ since $s\ge\sqrt r$.
Multiplying one plus the marking factors over labels produces the
desired exponential moment.

Assign a marked path to a tested cell $Q$ containing its end in
the first case, or choose a visited tested cell in the other two.
Use a color for each $(Q,h)$ supported on a box $\Omega_{Q,h}$ about
$Q$ of radius $(B_0+6h+3)s$, where $B_0=0$ for the first marking
and $B_0=A$ otherwise. The box may wrap or fill the torus. Use a
multiplier $0\le p_{Q,h}\le1$, equal to one up to distance
$(B_0+6h)s$ from $Q$, tapering to zero over distance $s$. Both
endpoints lie where it equals one. Write $\Pi_{Q,h}$ for orthogonal
projection on the constant on this box. The marked color operator is
\[
 H_{Q,h}=\delta^{-1}(1-\Pi_{Q,h})+g_h,\qquad
 g_h=\kappa B_h/\delta,\qquad \eta_h=e^{-\kappa B_h}.
\]
For sufficiently small fixed $\kappa$ the bin kernel is dominated by
$\eta_h p_{Q,h} e^{-\delta H_{Q,h}}p_{Q,h}$, since every entry of the
middle kernel is at least
$(1-e^{-1})e^{-\kappa B_h}/|\Omega_{Q,h}|$ and
$|\Omega_{Q,h}|\le C(B_0+h+4)^3s^3$.
For the first two markings enlarge $D$ and $h_0$, respectively,
so that $\kappa B_h\ge C_1 K^2$ throughout the bins used, where
$C_1=\max(16,8C_F+2)$ and $C_F$ is the constant in \eqref{eq:loc-upper}.
For the third marking this follows by decreasing $\rho$.
All these assertions hold with finite bin truncations, to which we
restrict until taking monotone limits.

Augment the one-particle space by the marked colors. On symmetric
tensors of order $N$ let $\mathcal H$ have the original kinetic and
interaction terms among original-color particles only and the displayed
one-body operators on marked colors. Let
\[
 v f=(f,(\sqrt{\eta_h}\,p_{Q,h} f)_{Q,h}),\quad
 \mathcal V=v^{\otimes N},\quad
 a(x)=\tfrac12\log\big(1+\sum_{Q,h}\eta_h p_{Q,h}(x)^2\big),
 \quad A_N=n_a .
\]
On the enlarged space $A_N$ uses the same site multiplier in every
color. It intertwines with $\mathcal V$, and
$\mathcal V^*\mathcal V=e^{2A_N}$ on the original space.
In particular $J_c=e^{-A_N}\mathcal V=\mathcal V e^{-A_N}$ is an
isometry and
\[
 \mathcal V^* e^{-\delta\mathcal H}\mathcal V
 =J_c^*(e^{A_N}e^{-\delta\mathcal H}e^{A_N})J_c .
\]
Expanding the marking product and dropping the nonnegative interaction
action incident to marked paths gives pointwise kernel domination by
$\mathcal V^* e^{-\delta\mathcal H}\mathcal V$. Compose with the
nonnegative symmetric outer kernel. Schatten H\"older with exponents
$\beta/(\beta-\delta)$ and $\beta/\delta$, followed by compression
min--max for this isometry, bounds the moment by
\begin{equation}\label{eq:loc-marktrace}
 \left(\frac{\Tr(e^{A_N}e^{-\delta\mathcal H} e^{A_N})^{\beta/\delta}}
 {Z_N}\right)^{\delta/\beta}.
\end{equation}
Here and below the numerator trace is in the enlarged symmetric space.

To control the power in \eqref{eq:loc-marktrace}, put
$\Sigma=\sum_h(B_0+h+4)^3\eta_h$ over the allowed bins.
There is a nonnegative potential $W$ on the original lattice such that
\[
 W(x)\le\frac C\delta\sum_{Q,h}\eta_h\mathbf1_{\Omega_{Q,h}}(x),
 \quad \|W\|_\infty\le C\Sigma/\delta,
 \qquad w=C\Sigma/\delta
\]
and the numerator is at most $\Tr e^{-\beta\mathcal H'}$,
where $\mathcal H'$ subtracts $W$ on original particles and the
constant $w$ on marked particles. Here is the verification. Put
$Y_t=e^{(2t/\delta-1)A_N}e^{-t\mathcal H}e^{A_N}$.
In the real part of the conjugated form on a one-particle jump edge
$x,y$ of rate $q(x,y)$ the loss is at most
\[
 q(x,y)\big(\cosh(a(x)-a(y))-1\big)
      (|f(x)|^2+|f(y)|^2)
\]
by direct expansion, since $|2t/\delta-1|\le1$.
At an original site, add $2a(x)/\delta$ from differentiation.
The edge increments are bounded by
$C s^{-1}\sum_{Q,h}\eta_h\mathbf1_{\Omega_{Q,h}}(x)$
by the padding. The local sum is $O(\Sigma)$ by the count of possible
centers, so the asserted $W$ suffices. On a marked box,
$\|a\|_\infty=O(\Sigma)$ and the total jump rate is at most
$1/\delta$, giving $w$. The losses are additive in the labels, as
one jump changes just one position. Thus
$\tfrac12\partial_t\|Y_t f\|^2\le-\langle Y_t f,\mathcal H'Y_t f\rangle$.
On the $k$th exterior power the same calculation uses the sum of
$k$ copies of $\mathcal H'$, whose lowest eigenvalue is the sum of
its $k$ lowest eigenvalues $E_i$. Since $Y_0=1$ and $Y_\delta$ is
positive, its eigenvalues $x_i$ in decreasing order satisfy
$\sum_{i\le k}\log x_i\le-\delta\sum_{i\le k}E_i$ for every $k$.
Taking maxima after subtracting $kt$ gives the corresponding inequality
for sums of positive parts above $t$. Integrate against
$q^2e^{qt}\,dt$ for $q=\beta/\delta$ to obtain the trace bound.

We may ensure $C\Sigma/\delta\le\rho/4$ by the bin thresholds.
Estimate the original-color partition function at $j\le N$ by
integrating the expectation of $n_W$ along $-tW$, $0\le t\le1$,
using \eqref{eq:loc-mean} on cell covers of the boxes. By
\eqref{eq:loc-upper} this gives
\[
 \log(Z_j^{(-W)}/Z_N)
 \le C_F\beta\rho(N-j)+C\beta \rho b s^3\Sigma/\delta .
\]
In the symmetric direct-sum decomposition there is one sector per
list of color occupations and no multinomial factor. Each marked
particle can pay $w+C_F\rho$ from $g_h/2$, since $\rho\delta\le4K^2$
gives $g_h/2\ge C_1\rho/8\ge(C_F+1/4)\rho$. Dropping the marked total-number
constraint, each box contributes at most
$2|\Omega_{Q,h}|e^{-\beta g_h/2}$ to the logarithm of the resulting
grand partition function, by its dimension and gap. As
$\beta/\delta\ge\log(1/\rho)/(4K^2)$ and $\kappa B_h\ge16K^2$,
we have $e^{-\beta g_h/2}\le \rho e^{-\kappa B_h}$ for small $\rho$.
Indeed split $\beta g_h/2$ equally, using $\beta/\delta\ge4$
for the second half.
After the exponent in \eqref{eq:loc-marktrace} the total logarithm
is therefore bounded by
\begin{equation}\label{eq:loc-markcost}
 C m b\sum_h (B_0+h+4)^3 e^{-\kappa B_h}.
\end{equation}
No constants depend on the bin truncation.

This proves \eqref{eq:loc-macro}, because for $s\ge D$ and $h\ge D/5$,
$b_h\ge cDh$. For \eqref{eq:loc-many}, the short-bin visitors counted
over all tested cells are bounded by $C_A h_0$ times the number of end
positions in a fixed enlargement of the union, whose exponential
tail follows from \eqref{eq:loc-exp}. For the long bins each path
contributes at most $C_A l$ visits. Apply exponential Markov to the
second marking and take $H$ large. For \eqref{eq:loc-irreg} one needs
a sum of $l$ at least $b/C_A$ over irregular visitors. The third
marking costs $O(m b e^{-c r})=o(b)$ in \eqref{eq:loc-markcost},
and Markov gives the assertion.
\end{proof}

\subsection{Anchor tests and their stability}

Use the following auxiliary walk law $\mathcal W_a$ from a site $a$.
Choose $v$ uniformly in $[-4s/u,4s/u]^3$ and run the walk of drift
$v$ from \eqref{eq:loc-heat}, projecting onto the torus. Its rates
are bounded uniformly for large $s$ since $P$ is fixed.
For a collection of fixed paths $\mathcal F$ define
\[
 A^-(a;\mathcal F)=
 \sum_{\omega\in\mathcal F:\ \min_t d(\omega(t),a)\le A_0s}
 \mathcal W_a\big(X_t=\omega(t)\text{ for some }t\in[t_0,u]\big).
\]
Define $A^+$ by using reversed paths. The time-reversed path at
a jump can be taken right-continuous, and ties at a prescribed time
have probability zero under the walk measures used here.

\begin{lemma}\label{lem:loc-scores}
Each regular path contributes at most $C/\sqrt r$ to either score.
For a set $\mathcal D$ of anchors mutually more than $r$ apart, the
sum over $\mathcal D$ of the contributions of one regular path is
at most $C(r^{-1/2}+u/r^3)$. The sum over all lattice anchors
is at most $Cu$. The constants here are independent of $P$.
\end{lemma}

\begin{proof}
Fix the drift first, and discard the spatial restriction for an upper
bound. On a window $[t,2t]\subset[t_0,u]$ with dyadic $t$ the density
of a walk started at $a$ is at most $Ct^{-3/2}$. At each time $t'$
in this window the sum of the densities at any specified site over
$\mathcal D$ is bounded by $C(t^{-3/2}+r^{-3})$. Indeed, sum
\eqref{eq:loc-heat} over the periodic lifts of the anchors, which
are still $r$-separated, translated together by $vt'$. A ball of
radius $b'$ contains at most $C(1+b'/r)^3$ such points. Sum on
shells of width $\sqrt t$ with exponentially decreasing bounds.
Over all sites as starting points the sum is exactly one.
For a hit one must coincide at the initial time, or at a jump of
one of the paths. For jumps of the fixed path there are at most
$100t$ specified times. For jumps of the free walk, integrate the
rates from the six neighbors of the target, at most a constant
times the same density bound over the window. This multiplies
each bound by at most $Ct$. Sum the resulting geometric series in
$t$ and average the drift. Time reversal gives the other score.
\end{proof}

\begin{definition}\label{def:loc-tests}
The \emph{cut} for a path requires regularity and that it stay
within $Rs$ of its lifted end. Fix a small absolute $c_0>0$ as
in Lemma~\ref{lem:loc-survive}. In the closed slab a slot is
\emph{eligible} if it is regular, stays within $Ds$ of its lifted end,
its start and end are each at distance greater than $r$ from all other
points in their respective tuples, and its scores $A^-$ at its start
and $A^+$ at its end are both at most $c_0$. Scores include the path
itself. Fix $0<\varepsilon<1/2$. A cell is \emph{usable} if
\begin{enumerate}[label=(\roman*)]
\item its end count lies in $[b_-m,b_+m]$,
\item it has only regular visitors and at most $Hm$ visitors,
\item at least $1-\varepsilon$ of its end slots are eligible.
\end{enumerate}
The stricter test keeps the same count interval, uses $Hm/2$,
$c_0/2$ and requires eligible fraction $\ge1-\varepsilon/2$.
A cell is \emph{defective} if its count is outside
$[2b_-m,b_+m/2]$, it has an irregular visitor or more than $Hm/2$
visitors, or at least $\varepsilon/4$ of its slots are ineligible
at score cutoff $c_0/2$. The defective test always uses actual
inner endpoints and all actual slab paths.
\end{definition}

\begin{proposition}\label{prop:loc-defect}
Fix $K,b_-,b_+$ as above. Take $D$ large enough that the
coefficient in \eqref{eq:loc-macro} is at most
$\varepsilon b_-/1000$. Next take $\zeta$ sufficiently small and $H$
large enough in \eqref{eq:loc-many}, and then $P$ sufficiently large.
There is $q_{\rm cl}(\rho)\to0$ as $\rho\downarrow0$ such that
\[
 \mathbb P_{\rm cl}(\text{all cells in }\mathcal B
             \text{ are defective})\le q_{\rm cl}(\rho)^b .
\]
\end{proposition}

\begin{proof}
In a cell with the stricter visitor bound, consider slots satisfying
regularity, the macro test and both isolation tests. Their starting
anchors are $r$-separated and lie within $Ds$ of the cell, and their
ends are $r$-separated in it. Every path counted in their scores
visits this cell, since $D+A_0<A$. By Lemma~\ref{lem:loc-scores}
the number of such slots failing either score test at $c_0/2$ is at
most
\[
 C c_0^{-1} Hm(r^{-1/2}+u/r^3)
 \le C c_0^{-1} Hm(r^{-1/2}+4K^2/(P\zeta^3)).
\]
It can be made smaller than $\varepsilon b_-m/8$.

It follows that each defect implies a count failure, a visitor
failure, at least $\varepsilon b_-m/16$ macro failures, or at
least $\varepsilon b_-m/16$ nonisolated ends or starts among the
macro-conforming slots. For starts enlarge the cell by $Ds$, at
cost at most $C(D+2)^3$ in the volume of a coarse cover. Choose
$\zeta$ small enough to absorb the first term in
\eqref{eq:loc-isolation} for this enlargement. For any fixed reason
and specified subset of $b'$ cells, the probability they all have
this reason is at most $C\exp[-c b'\min(m,\sqrt r,\lambda_0m)]$
by Lemmas~\ref{lem:loc-occup} and \ref{lem:loc-visits} and
exponential Markov. In counting nonisolated starts each slot has
only one end cell, preventing double counting. At least a fixed
fraction of the cells have a common reason. Summing over its
choice and the at most $2^b$ subsets gives the result, since
$\lambda_0 m\ge c\zeta K^3\rho^{-1/3}$.
\end{proof}

\begin{lemma}\label{lem:loc-dummy}
In each closed witness require \emph{both} dummy sites $x,z$
to be at distance greater than $r$ from every site of the outer
tuple $Y$, as well as to have end scores at most $c_0$.
For the base law the two dummy sites are independently uniform on
the torus, and their cells must pass the ordinary visitor test.
For a uniform site $x$ independent of the slab, the probability
it lies within $r$ of any actual end is at most $C\zeta^3$.
The probability it lies in a cell satisfying the ordinary visitor
test but has end score greater than $c_0$ is at most
$CH K^2/(P c_0)$. These bounds apply separately to either
independent dummy site.
\end{lemma}
\begin{proof}
At fixed paths, the first bound follows by summing the volumes of
$N$ balls. In each cell passing the test, at most $Hm$ paths can
contribute and they are regular. Apply the last assertion of
Lemma~\ref{lem:loc-scores} and divide by the cell volume. Use
$m u/s^3\le C K^2/P$.
\end{proof}

The following locality facts will be used for the change of measure.
Under replacement of paths on at most two simple cell paths with a
bounded number of slots per end cell, all old and new paths being on
their cuts, the number of visitors to a given cell changes by at most
a constant depending on $R$ and the multiplicity bound. The existence
of an irregular visitor is unchanged. The score of a given anchor
changes by $O_R(r^{-1/2})$ by Lemma~\ref{lem:loc-scores}.
Indeed only altered paths whose ends lie within $(A+R+2)s$
of the cell or $(A_0+R)s$ of the anchor can matter. The same estimates
allow a bounded number of additional exceptional ends. Thus these
changes fit the strict margins as $\rho$ decreases. When end tuples
used for isolation are unchanged and unordered starts are unchanged,
the eligibility of an unaltered macro-conforming slot is exactly
unchanged away from these neighborhoods, enlarged by $Ds$ to include
its starting anchor. A macro failure remains ineligible.
Cell index distance $R_*=\lceil1000R\rceil$ suffices including
rounding and one neighboring-cell reassignment.

\subsection{Uniform survival of a proposed bridge}

\begin{lemma}\label{lem:loc-survive}
Suppose $S,E$ have distance at most $(D+10)s$.
Write $\pi_{S,E}$ for the probability bridge of the nearest lift
of duration $\delta$. Let $\mathcal F$ be any fixed family of
untouched paths, with at most $Hm$ visitors to the cell of $E$,
all these visitors regular. Suppose that the two anchors are
more than $r$ from the corresponding endpoints in $\mathcal F$
and that
\[
 A^-(S;\mathcal F)\le c_0,\qquad A^+(E;\mathcal F)\le c_0.
\]
For sufficiently small absolute $c_0$, large fixed $P$, and then
sufficient dilution,
\begin{equation}\label{eq:loc-survive}
 \pi_{S,E}(\text{cut and no contact with }\mathcal F)\ge p_*>0 .
\end{equation}
Here $p_*$ may depend on the fixed cutoffs. For any one other
\emph{fixed} regular path $\omega$ with corresponding endpoints more than $r$
away, the $\pi_{S,E}$ probability of contact with $\omega$ on the cut is at
most $C(D)r^{-1/2}$. In particular the first bound, with $p_*/2$,
allows any fixed bounded number of such additional paths.
\end{lemma}

\begin{proof}
We work in the lifts and count contacts after projection. Take $L$
large compared with $As$. For the last assertion there is no contact
on the two microscopic intervals by the endpoint restraints. Up to
$\delta/2$ the law of the bridge is dominated by $C(D)$ times the
free walk by \eqref{eq:loc-heat}--\eqref{eq:loc-clt} and the Markov
property. Apply the one-path dyadic argument of
Lemma~\ref{lem:loc-scores} at zero drift to $\delta/2$.
Repeat in reverse. By the same domination the chance that the
bridge is irregular is $o_\rho(1)$.

To obtain \eqref{eq:loc-survive} against the whole background,
choose independent intermediate sites uniformly in the lattice
cubes of radius $s$ about the $P-1$ equally spaced intermediate
points of the segment from $S$ to $E$. Given these waypoints,
use independent walk bridges on successive intervals of duration $u$.
This law is dominated by $C(P,D)\pi_{S,E}$. Indeed every waypoint mass
is at most $Cs^{-3}$, the full transition probability is at most
$Cs^{-3}$, and each step transition probability is at least
$c(P)s^{-3}$ by \eqref{eq:loc-clt}, since successive displacements
are at most $3s$.

For any step with random terminal waypoint, given its starting point,
the step law is dominated by an \emph{absolute} constant $C_1$ times
$\mathcal W_a$ from that point $a$. The drifted endpoint density
averaged over the drift cube is at least $c s^{-3}$ at every target site.
Indeed integrate the lower bound $c u^{-3/2}$ of
\eqref{eq:loc-clt} over velocities within $1/\sqrt u$ of the required
displacement divided by $u$. These velocities have relative volume
$\ge c(\sqrt u/s)^3$. Conditional on a lifted endpoint the tilted and
untilted bridges coincide, since the likelihood ratio of the walks
is an exponential depending only on displacement and time. Reverse
the last step for the same conclusion.

Call a step bad if it leaves the ball of radius $Rs$ about $E$ or
hits a member of $\mathcal F$ visiting the end cell during the time
interval $[t_0,\delta-t_0]$, meaning that only contacts in that
interval are tested and all visitors over the full slab are included.
The escape probability is at most $C e^{-cP}$. Indeed starts of
steps are within $(D+11)s$ of $E$, deterministic drift travel is at
most $4s$, and the centered walk excursion bound applies, also to
the reversed last step. On the first and last steps the probability
of a hit \emph{without escape} is at most $C_1 c_0$. Indeed the
contact then lies within $(R+D+10)s<A_0s$ of the corresponding
anchor, so its target is counted in the score. Escapes have already
been charged. On each interior step integrate the starting
site, of density at most $C/s^3$, independently of the dominating
drift. Hence the projected position has maximal mass $\le C/s^3$
at each time. Initial coincidences, jumps of the target (at most
$100u$), and jumps of the walk therefore cost at most
$C(1+u)/s^3$ per visitor by the same jump argument as before.
The sum over visitors is at most $C H K^2/P$ for large $s$.
Choose $c_0$ small and $P$ large so each bad probability is below
$1/10$, increasing $P$ as required in the preceding tests.

Each bad event is independent of all events at least two steps
earlier together, since steps use just their endpoint waypoints
and a fresh independent bridge randomization. Inductively, conditional
on success of all preceding steps, the probability of failure of
the next is at most $(1/10)/(4/5)<1/5$, by dropping the immediately
preceding condition in the numerator. Thus all steps succeed with
probability at least $(4/5)^P$. Returning to the original bridge
costs only the fixed domination factor $C(P,D)$. Subtract its
$o_\rho(1)$ probability of irregularity. On the resulting event
the boundary restraints exclude the omitted early and late contacts
with visitors, and the macro restraint excludes contacts with
nonvisitors. This proves the positive lower bound.
\end{proof}

\begin{lemma}\label{lem:loc-restore}
Consider a family of bridges with a common untouched background, with
the endpoint, score and visitor hypotheses of
Lemma~\ref{lem:loc-survive} for each row, including each row to be
added. Assume that the
starts are mutually more than $r$ apart and so are the ends, and that
at most a fixed number of other selected paths can meet any one on
their cuts. Some selected paths can be fixed on their cuts. Under
the product bridge law with cuts and any subset of incident
repulsive pair weights imposed, whenever its normalizer is positive,
every integrated single-path law
conditional on the others has density at most $2/p_*$ relative to
its original probability bridge. Adding one pair weight with an
integrated endpoint costs a factor at least $1-Cr^{-1/2}$ in the
normalizing integral. Adding an entire new bridge with its cut,
its background and any of its pair weights costs at least $p_*/2$.
\end{lemma}
\begin{proof}
Every conditional normalizing factor lies between $p_*/2$ and one
by the survival estimate, using zero contacts with the fixed family
and the bounded number of possible neighbors. The conditional
density bound follows. For a missing pair weight, condition on all
paths except an integrated one of the pair. The weight loss is at
most the indicator of contact, so the single-path bound and the
last assertion of Lemma~\ref{lem:loc-survive} give the claimed cost.
Integrating a new bridge last gives the final assertion directly.
\end{proof}

\subsection{Transfer of defects to an open slab}
For two cells $a,b$, take the closed slab, sum over a label $i$ with
outer endpoint $Y_i\in b$, replace only its inner end by a site of
$a$ summed with counting measure, and multiply by $1/(NV)$.
The paths and all interactions in the slab use the actual inner
ends. The outer kernel still uses $Y$. Call this measure $\mu_{ab}$,
retaining the label if desired.

\begin{lemma}\label{lem:loc-transfer}
For any symmetric event $\mathcal E$ of actual slab paths,
\[
 \mu_{ab}(\mathcal E)\le C M^{-2}
             \mathbb P_{\rm cl}(\mathcal E)^{1/4}.
\]
In particular, requiring every cell of a fixed $b'$-cell collection
to be defective costs at most $C M^{-2}q_{\rm cl}^{b'/4}$.
\end{lemma}
\begin{proof}
This is the lattice form of \cite[Proposition 7.3]{OAIdu}.
Write $H_N$ for the original Hamiltonian,
$K_{\mathcal E}$ for the tested slab kernel, and
$B_{\mathcal E}=K_{\mathcal E}e^{-(\beta/2-\delta)H_N}$, with the
actual inner ends indexing rows of the kernel. Symmetry permits
restriction to the symmetric space. The trace identity there is
\[
 NV Z_N\mu_{ab}(\mathcal E)=
 \Tr e^{-\beta H_N/2}\,a^*(\mathbf1_b)a(\mathbf1_a) B_{\mathcal E},
\]
where $a(f)$ is the usual annihilation operator. Indeed the product
of the two field operators sums the one-particle replacement over
labels. Apply Hilbert--Schmidt Cauchy--Schwarz, using
$a^*(\mathbf1_b)a(\mathbf1_b)\le |b|n_b$ and the same for $a$.
The first squared norm is at most $C s^3 Z_N m$ by translation
invariance. In the second, replace the adjoint tested kernel by
the untested one, which increases the trace since all kernels are
nonnegative, including after permutation averaging. This gives
\[
 \Tr B_{\mathcal E}^* n_a B_{\mathcal E}
 \le \Tr e^{-(\beta-\delta)H_N}n_a K_{\mathcal E}
 = Z_N\mathbb E_{\rm cl}(n_a\mathbf1_{\mathcal E})
 \le C Z_N m\,\mathbb P_{\rm cl}(\mathcal E)^{1/2}.
\]
The last step uses the second moment in the proof of
Lemma~\ref{lem:loc-occup}. Multiply this bound by $|a|\le Cs^3$
for the second squared norm and use $s^3m/(NV)=M^{-2}$.
\end{proof}

\section{Lattice paths and the second moment}\label{sec:paths}

\subsection{Feynman--Kac representation}
Let $\Lambda=(\Z/L\Z)^3$, $V=L^3$, and $\Delta f(x)=\sum_{y\sim x}(f(y)-f(x))$, where $y\sim x$ means $|x-y|_2=1$ (unoriented
axis bonds). For $U\in(0,\infty)$ the \emph{labelled} operator on the full tensor space $\ell^2(\Lambda^N)$ is
$H^{(U)}_N=\sum_{i=1}^N(-\Delta_i)+U\sum_{i<j}\mathbf 1\{x_i=x_j\}$. Let $\mathrm{Inj}\subset\Lambda^N$ be the injective configurations and
$P_{\rm inj}$ the coordinate projection onto $\ell^2(\mathrm{Inj})$. For $U=\infty$ put
$H^{(\infty)}_N=P_{\rm inj}\big(\sum_i(-\Delta_i)\big)P_{\rm inj}$ on $\ell^2(\mathrm{Inj})$. Its diagonal is $6N$ for every
configuration and its off-diagonal entries are $-1$ for single hops along axis bonds between injective configurations. Its negative
$-H^{(\infty)}_N$ is the generator of independent walks \emph{killed} on entering $\Lambda^N\setminus\mathrm{Inj}$, not of the
exclusion process (whose diagonal would count only the allowed moves). All these operators commute with permutations of labels. The bosonic Hamiltonians are their
restrictions to symmetric functions; for $U=\infty$ this is $-\sum_{\langle xy\rangle}(b_x^\dagger b_y+b_y^\dagger b_x)+6N$ for
hard-core bosons, the sum running over unoriented axis bonds. The symmetrization $P_{\rm sym}$ is applied once, to the labelled kernel.

Let $\omega_1,\dots,\omega_N$ be independent continuous-time random walks on $\Z^3$ with generator $\Delta$ (rate one per edge),
projected to $\Lambda$. With $\tau_{ij}(\omega;[0,t])=\int_0^t\mathbf 1\{\omega_i(u)=\omega_j(u)\}\,\dd u$ put
\[
  \Phi^{(U)}(\omega)=\exp\Big(-U\sum_{i<j}\tau_{ij}(\omega;[0,t])\Big)\quad(U<\infty),\qquad
  \Phi^{(\infty)}(\omega)=\mathbf 1\{\omega(u)\in\mathrm{Inj}\ \forall u\in[0,t]\}.
\]
\begin{proposition}\label{prop:FK}
For $U<\infty$ and $X,Y\in\Lambda^N$, and for $U=\infty$ and $X,Y\in\mathrm{Inj}$,
\[
 e^{-tH^{(U)}_N}(X,Y)=\mathbb E_X\big[\Phi^{(U)}(\omega);\,\omega(t)=Y\big]\ \ge0 .
\]
The kernel of $e^{-tH^{(U)}_N}P_{\rm sym}$ is $(N!)^{-1}\sum_\sigma e^{-tH^{(U)}_N}(X,\sigma Y)$; it is nonnegative and invariant under
separate permutations of the two tuples. For $t>0$, as $U\uparrow\infty$, $\Phi^{(U)}\downarrow\Phi^{(\infty)}$ almost surely. Hence,
at fixed $N$, $L$ and $t>0$, the labelled kernels converge entrywise to the kernel of $e^{-tH^{(\infty)}_N}$ extended by zero off
$\mathrm{Inj}\times\mathrm{Inj}$.
\end{proposition}
\begin{proof}
For $U<\infty$ this is the Feynman--Kac formula for the finite-state generator $\sum_i\Delta_i$ with potential
$U\sum_{i<j}\mathbf 1\{x_i=x_j\}$. For $U=\infty$ it is the Feynman--Kac formula with killing on leaving $\mathrm{Inj}$, whose
sub-Markov generator is $-H^{(\infty)}_N$. Nonnegativity holds because the off-diagonal entries of $-\Delta$ are nonpositive. If a path
leaves $\mathrm{Inj}$ during $[0,t]$ (including at time $0$) it stays outside for a positive time almost surely, so some
$\tau_{ij}>0$ and $\Phi^{(U)}\to0$. Otherwise $\Phi^{(U)}=1$. Monotonicity in $U$ is clear, and dominated convergence gives the
kernel limit.
\end{proof}
The key monotonicity, used throughout this section, is
\begin{equation}\label{eq:mono}
  \mathbf 1\{\text{no coincidence of the paths concerned}\}\ \le\ \Phi^{(U)}\ \le\ 1\qquad(U\in(0,\infty]).
\end{equation}

\subsection{Conventions and kernel ratios}
Bridges, lifts, the slab of length $\delta=s^2$, the closed law, $q_0$ and the measure $\mu$ are defined exactly as in
\cite[\S5, \S9]{OAIdu}, with the following changes.
\begin{itemize}[leftmargin=1.5em]
\item Brownian bridges become random-walk bridges. The full torus kernels sum over \emph{all} lifts; on the cuts only the nearest
  lift contributes (Lemma~\ref{lem:hk}), and the bridges used on the cuts are those of Lemma~\ref{lem:loc-survive}.
\item $\dd z/V$ becomes the uniform law on sites. The dummy site $x$ is uniform on the sites of its cell.
\item Regularity, cut, eligibility, scores and environmental tests are those of Definition~\ref{def:loc-tests}.
\item \emph{Dummy isolation.} In \emph{each} closed witness the acceptance requires both dummy sites $x,z$ to be at distance greater
  than $r$ from every site of the outer tuple $Y$, in addition to the score tests of \cite[\S9.1]{OAIdu} (Lemma~\ref{lem:loc-dummy}).
  Without it a hard-core proposal can have normalizer zero.
\item Cell sides are $\lfloor s\rfloor$ or $\lceil s\rceil$, so the factor $m$ of \cite[(26)]{OAIdu} becomes $m_a=N|a|/V$ exactly,
  and in \cite[(34)]{OAIdu} we use only the inequality $m_a m^{-2}|b|/V\le C/N$.
\end{itemize}

\begin{lemma}\label{lem:hk}
For $|x|\le(D+10)s$ and $\delta=s^2$ the free kernel satisfies $k_\delta(x)\in[c\,\delta^{-3/2},C\,\delta^{-3/2}]$, with $c,C$
depending only on $D$. On the cuts only nearest lifts occur, so the free endpoint kernels factor out of every cut integral, and the
kernel ratio \cite[(28)]{OAIdu} is at most $e^{C|h|}$.
\end{lemma}
\begin{proof}
The two bounds are \eqref{eq:loc-heat} and \eqref{eq:loc-clt} at zero drift with $B=D+10$. A path on its cut stays within $Rs$ of its
lifted end, and $L\gg Rs$, so one lift contributes. In (28) only the factors on $d$ remain, each displacement is at most $(D+10)s$, and
$|d|\le2|h|$.
\end{proof}

\subsection{Hypotheses on the comparison fibers}
We use the notation of \cite[\S9--\S10]{OAIdu}, recalled in Section~\ref{sec:loc-cross} below: the witnesses $C,\widehat C$, the
open state $O$, the reverse state $B$, the tuples $I,I'$ with cell paths $P,P'$, and $h=I\cap I'$, $d=h\cup\operatorname{pred}_I(h)$,
$j=I\setminus d$, $l=I'\setminus h$, and the untouched labels $\mathcal L$.

\begin{lemma}\label{lem:fiber}
On the nonzero domain of the second-moment integrand the following hold.
\begin{enumerate}[label=(\roman*)]
\item Every path of $I\cup I'$ in $C$, $\widehat C$ and $O$ is on its cut.
\item The start multiset of $I\cup I'$ is the same in $C,\widehat C,O,B$. Every selected start is at distance greater than $r$ from all
  other starts and has start score at most $c_0$ against $\mathcal L$.
\item Every ordinary selected end is at distance greater than $r$ from all other points of $Y$ and has end score at most $c_0$ against
  $\mathcal L$. The same holds for the dummy ends $x,z$, in both witnesses.
\item Every end cell of a label of $I\cup I'$, and each of $a,b$, has at most $Hm$ visitors from $\mathcal L$, all regular.
\item All displacements of labels of $I\cup I'$ in $B$ are at most $(D+10)s$. (Untouched labels are not constrained.)
\item At most $C(R)$ other paths of $I\cup I'$ can meet a given one on the cuts, and corresponding endpoints of any two distinct rows are
  more than $r$ apart.
\end{enumerate}
Hence every row integrated or added in Proposition~\ref{prop:denoms} satisfies the hypotheses of Lemmas~\ref{lem:loc-survive} and
\ref{lem:loc-restore} against $\mathcal L$, every other selected path being a fixed regular path on its cut.
\end{lemma}
\begin{proof}
(i) holds by the two selections and the two proposal cuts. (ii): the two cyclic rotations of eligible starts cover the union of the
two tuples, and eligibility includes isolation and small scores. (iii): each ordinary end is eligible in one of the witnesses; the
dummy ends pass the dummy tests in both witnesses, because the acceptance indicator inside $h_\gamma(X,I)$ is computed in $X$. (iv):
each end cell of a selected label is a path cell, so it passes the visitor test in at least one witness, and $a,b$ pass it by
geometric acceptance; restriction to the subfamily
$\mathcal L$ only lowers the visitor count. This uses a usable witness cell, not the baseline comparison. Scores in (ii)--(iii) are sums
of nonnegative contributions over paths, so they also decrease on restriction to $\mathcal L$. (v): a successor in $h$ has an eligible
start in $C$; for a successor outside $h$ the start agrees with that in $\widehat C$; the special end $x\in a$ pairs with the start
$S^C_{i_0}$ of the first label; this label is eligible in $C$, so $S^C_{i_0}$ lies within $Ds$ of $Y_{i_0}\in a$ and the displacement
is at most $(D+2)s$. (vi): the two cell paths are simple, so each cell carries at most two selected labels according to the outer tuple, plus at most one
exceptional inner endpoint (the actual inner end of $i_0$ in $O$, moved to $b$), and a path
on its cut stays within $Rs$ of its lifted end. Endpoint separation is (ii)--(iii).
\end{proof}

\subsection{Denominators and restoration on partition functions}
Write $Z[G,X]$ for the cut integral of probability bridges on the labels $G$ in state $X$, including the weights internal to $G$ and
those against $\mathcal L$ only. For the denominators $Z_I(X)$ of Section~\ref{sec:loc-cross}, which include the endpoint kernels,
write $\bar Z_I(X)=Z_I(X)/\prod_{i\in I}k_\delta(\cdot)$, dividing by the free nearest-lift endpoint kernels of the labels of $I$ in
state $X$. Thus $\bar Z_I(X)$ is the corresponding integral of probability bridges, and no kernel is paid twice: the kernels are
handled once, by Lemma~\ref{lem:hk}. We never condition on earlier success events: each step adds one pair weight with at least one integrated member, or one entire
new bridge, and Lemma~\ref{lem:loc-restore} bounds the change of the normalizing integral.

\begin{proposition}[Lattice form of {\cite[(29), (29a)]{OAIdu}}]\label{prop:denoms}
On the nonzero domain, with constants uniform in $U\in(0,\infty]$ given the hypotheses (which come from Section~\ref{sec:lattice-local}
and need $U\ge U_0$; the constants then depend only on $U_0$):
\begin{enumerate}[label=(\alph*)]
\item $\bar Z_{I'}(O)\ge Z[l,O]\exp(-C|h|-Cr^{-1/2}J)$;
\item $\bar Z_{I}(O)\ge Z[j,C]\exp(-C|h|-Cr^{-1/2}J)$, using $O_j=C_j$;
\item fix $\mathcal L$, $B_l=C_l$ and $B_{j\setminus j_n}$, where $j_n$ contains the $j$ labels whose end cells are within $2R+5$ of
  $l$. Then the cut integral over $B_{j_n}$ with its internal weights and its weights to $\mathcal L$ and to $B_{j\setminus j_n}$ is at
  most $\exp(C|h|+Cr^{-1/2}J)$ times the cut integral over $(B_{j_n},B_d)$ with all weights incident to $j_n\cup d$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:fiber} each row below meets the hypotheses of Lemma~\ref{lem:loc-restore}, and each normalizer stays positive. Pairs
whose end cells are more than $2R+5$ apart cannot meet on the cuts. By simplicity there are at most $C(R)J$ near pairs between $l$ and
$j$, and at most $C(R)|h|$ near pairs involving $d$.

(a) Start from $Z[l,O]$. First add, one at a time, the missing pairs from the integrated $l$ to the frozen paths of $j$ and $d\setminus h$:
each costs at least $1-Cr^{-1/2}$. Then add the paths of $h$ one at a time, each as an entire new bridge with its cut, its background
$\mathcal L$ and all its pair weights to $l$, $j$, $d\setminus h$ and the earlier $h$: each costs at least $p_*/2$. The result is
$\bar Z_{I'}(O)$, and $(1-Cr^{-1/2})^{C(R)(J+|h|)}(p_*/2)^{|h|}\ge\exp(-C|h|-Cr^{-1/2}J)$.

(b) Start from $Z[j,O]=Z[j,C]$. Add the missing pairs from the integrated $j$ to the frozen $l$, at cost $1-Cr^{-1/2}$ each. Then add the
paths of $d$ one at a time, with cut, background and all pair weights to $l$, $j$ and the earlier $d$, at cost $p_*/2$ each; $|d|\le2|h|$.

(c) Start from the partially frozen $j_n$ integral on the left. Add the missing pairs from the integrated $j_n$ to the frozen $l$, at cost
$1-Cr^{-1/2}$ each. Then add the paths of $d$ one at a time, with cut, background $\mathcal L$, and pair weights to $l$, to the frozen
$j\setminus j_n$, to $j_n$ and to the earlier $d$, at cost $p_*/2$ each. No path of $j\setminus j_n$ can meet $l$. This pays a fixed
cost $O_R(|h|)$ times and a vanishing cost $O_R(J)$ times.
\end{proof}

\begin{remark}
In \cite{OAIdu} these bounds come from Jensen's inequality with expected interactions. That route fails for $U=\infty$ and is not uniform
as $U\to\infty$. The chains above use only \eqref{eq:mono} through Lemma~\ref{lem:loc-restore}, so they cover soft and hard cores at once.
For hard spheres in the continuum, \cite{OAIgs} already uses bridge laws conditioned on avoiding the frozen paths; the lattice chains
above are the counterpart that is uniform for every $U\ge U_0$.
\end{remark}

\subsection{Stability of the selection constraints}
In $B$ use the outer tuple $Y$, including $Y_e$, for cell counts and end isolation, and declare the exceptional slot $e$ ineligible.
All actual paths, including the exceptional one, enter scores and visitor tests. Let $S_0(B)$ be the unusable cells under
Definition~\ref{def:loc-tests}, and $S_1(B)$ those failing its stricter test (same count interval, visitor bound $Hm/2$, score cutoff
$c_0/2$, eligible fraction $1-\varepsilon/2$). Write $S(C),S(\widehat C)$ for the unusable cells of the two witnesses.

\begin{lemma}[Lattice form of {\cite[Lemma~10.2]{OAIdu}}]\label{lem:stab}
Fix feasible data as in Proposition~\ref{prop:denoms}(c). For \emph{every} replacement of $B_{j_n},B_d$ on the cuts, and the witnesses
$C,\widehat C$: $S(C),S(\widehat C)\subseteq S_1(B)$; $S(C)=S_0(B)$ outside distance $R_*$ of $P$; and $S(\widehat C)=S_0(B)$ outside
distance $R_*$ of $P'$. In these far cells all eligibility indicators and eligible counts agree as well.
\end{lemma}
\begin{proof}
The state $C$ differs from $B$ only on $I$, and $\widehat C$ only on $l,d,j_n$. Every changed path satisfies its cut, so it is regular
and stays within $Rs$ of its lifted end. Its end cell lies within $2R+5$ of $P$ or $P'$; the special end lies in $a$. Each cell carries
at most two changed slots, one from each simple cell path. We check each test of Definition~\ref{def:loc-tests}.
\begin{enumerate}[label=(\roman*)]
\item \emph{Counts.} They use the outer tuple $Y$, which is the same in all states.
\item \emph{Visitors.} A changed path can visit the $As$-neighbourhood of a cell $Q$ only if its end cell is within $(R+A+2)s$ of $Q$.
  At most $C(R)$ changed slots qualify, so visitor counts change by at most $C(R)\le Hm/2$ for $\rho$ small. Changed paths are regular,
  so the existence of an irregular visitor is unchanged.
\item \emph{Scores.} Scores are computed from the actual paths. By Lemma~\ref{lem:loc-scores} each regular path contributes at most
  $Cr^{-1/2}$ to a score, even when it passes close to the anchor. At most $C(R)$ changed paths can contribute, so every score at an
  unchanged anchor changes by at most $C(R)r^{-1/2}\le c_0/2$ for $\rho$ small.
\item \emph{Regularity and macro radius $Ds$} are properties of a slot's own path, and unchanged slots keep their paths.
\item \emph{Isolation.} The start tuple is unchanged as an unordered tuple, and the outer ends are unchanged. The exceptional inner end is
  covered by the outer-end convention, and the dummy sites carry their own isolation and score tests (Lemma~\ref{lem:loc-dummy}).
\end{enumerate}
Hence a cell passing the stricter test in $B$ has, in either witness, the same count, at most $Hm$ visitors (all regular), scores at
most $c_0$ at all unchanged eligible-candidate anchors, and eligible count at least $(1-\varepsilon/2)n_Q-2\ge(1-\varepsilon)n_Q$ for
$m$ large. This proves the inclusions by contraposition.

For the far equalities, take a cell $Q$ at distance more than $R_*$ from $P$ (respectively $P'$). No changed path in the respective
comparison visits the $As$-neighbourhood of $Q$, or the $A_0s$-neighbourhood of any anchor within $Ds$ of $Q$, because
$R+2R+5+A+A_0+D<R_*=\lceil1000R\rceil$. A slot whose anchor lies farther away fails the macro test and is ineligible in both states.
So every test in $Q$ is computed from identical data.
\end{proof}

\subsection{The averaged opening and its second moment}\label{sec:loc-cross}
We give the comparison in detail to identify where hard-core avoidance and lattice conventions enter. Use the cell skeletons, admissible
ordered pairs and deterministic detours of \cite[Section 8]{OAIdu}. These are statements about $(\Z/n\Z)^3$. Admissible pairs form at
least a fixed fraction $\upsilon>0$ of all ordered pairs. For independent skeletons $\gamma,\gamma'$ for the same pair let $J_0$ count
vertex occurrences on either skeleton within cell distance $R_*$ of the other, counting both directions. Put
$S_B=\sum_{z\in\gamma}\exp(-d_\infty(z,\gamma')/B)$. By \cite[Lemma 8.1]{OAIdu} there are uniform bounds
\[
 \mathbb E e^{\alpha J_0}\le C,\qquad
 \mathbb E e^{\xi(B) S_B}\le C(B),\qquad
 \alpha=c_{\rm hit}/(1+R_*)^2,\quad \xi(B)>0 .
\]
Take $\varepsilon=\alpha/20$, as at the start of \cite[\S8.2]{OAIdu}, which also decreases the absolute constant in $\alpha$ if necessary. The detour rule rejects if an unusable nearest-neighbor component has
at least $n/4$ cells or either endpoint lies in a filled component. Otherwise it returns a simple path of sup-norm-one steps through
usable cells. Its detours are adjacent to components hit by the skeleton and use at most six times their total size in vertices.
Removing whole components not hit by the skeleton preserves acceptance and the path \cite[Lemma 8.2]{OAIdu}. By
Proposition~\ref{prop:loc-defect} the rejection probability for fixed endpoints is bounded by
\[
 M(Cq_{\rm cl})^{\lceil n/4\rceil}+C\sum_{j\ge1}(j+1)^3(Cq_{\rm cl})^j .
\]
Indeed count connected sets by rooted tree walks, using that a fill of a $j$-cell component is in its bounding box.

\begin{proposition}\label{prop:loc-second}
There are a positive measure $\mu$ of mass $q_0=\langle u_0,\gamma^{(1)}u_0\rangle/N$ and a subprobability $\nu=f\mu$ of mass at
least $\upsilon/2$ such that $\int f^2\,\dd\mu\le C$ uniformly in the parameters of Theorem~A after fixing the cutoffs. Here
$0<T\le T_*(\rho)$ and $U_0\le U<\infty$; the cases $U=\infty$ and $T=0$ follow by the finite-volume limits of
Section~\ref{sec:assembly}.
\end{proposition}
\begin{proof}
We use the opening of \cite[Sections 9--10]{OAIdu}. Denote the slab starts by $S$ and the outer ends by $Y$. For $\mu$, average a label
$i_0$ with factor $1/N$ and replace its inner end by a uniform site $z$ of the torus, keeping its outer end. The resulting trace inserts
$N^{-1}\sum_i(|u_0\rangle\langle u_0|)_i$ and hence has mass $q_0$. Keep $i_0$ as a coordinate and add a dummy site $x$ uniform in the
cell $a$ of $Y_{i_0}$.

For $\nu$, start with the closed slab $C$ and two independent uniform sites $x,z$ of the whole torus, in cells $a,b$ respectively. On an
admissible pair take a skeleton and adapt it as above. Require also that both dummy sites are farther than $r$ from every $Y_i$ and have
end scores at most $c_0$; reject otherwise. Geometric acceptance ensures that $a,b$ pass the visitor test. By Lemma~\ref{lem:loc-dummy},
the geometric bound and the fact that the pair probabilities are $(1+O(1/s))/M^2$, the accepted mass is at least $\upsilon/2$. Select a
uniform eligible label independently in each successive path cell to get the ordered tuple $I$, starting at $i_0$. Write
$h_\gamma(C,I)$ for the product of these choice probabilities, including the acceptance indicator (computed in $C$) and the path
indicators. Write $(p_I S)_i=S_{\operatorname{pred}_I(i)}$ on the tuple, with cyclic predecessor, leaving other labels fixed. In the open
state $O$ take starts $p_I S^C$, inner ends $Y$ with $Y_{i_0}$ replaced by $z$, and resample the selected paths from their original
interacting conditional kernel on the cuts. Other paths are unchanged. The new displacements are at most $(D+10)s$ by eligibility and
cell adjacency. The background is a subfamily of the original paths, and scores and visitor counts only decrease on restriction. The new
starts are isolated by selection and the ends by selection and the dummy test. Inserting the selected bridges one at a time by
Lemma~\ref{lem:loc-restore} shows that the proposal normalizer is positive, before any density is written.

For fixed endpoints and complement paths, let $W_I^X$ be the product of unnormalized bridge measures on $I$ in state $X$ times all
weights incident to $I$, each pair once. Let $Z_I(X)$ be its mass on the cuts and $c_I^X$ their indicator. Write $W(C)$ for the full
slab measure. Inverting the permutation gives
\[
 f(O)=m_a\,\mathbb E_\gamma\sum_{I:\,\operatorname{first}(I)=i_0}
 \frac{c_I^O}{Z_I(O)}\int h_\gamma(\widehat C,I)\,\dd W_I^{\widehat C},\qquad m_a=N|a|/V ,
\]
where $\widehat C$ has starts $p_I^{-1}S^O$, ends $Y$ and the same complement. Zero contributions are omitted. Indeed the outer kernel is
invariant under permutation of starts, and the target's selected kernel cancels the proposal kernel before normalization. The remaining
ratio is $(1/V)/(1/(N|a|))$. This is the counting-measure version of \cite[(26)]{OAIdu}.

To evaluate $\int f\,\dd\nu$, let $I'$ be the tuple that made $O$ from $C$, and $I$ the tuple in the density, with independent skeletons
$\gamma',\gamma$. They share the first label. Call their cell paths $P',P$. Suppressing the common outer kernel, the start and end sums,
the expectation in the two dummy sites and skeletons, and $m_a$, the measure to integrate at fixed choices is
\[
 \dd W(C)\,h_{\gamma'}(C,I')\,\frac{c_{I'}^O\,\dd W_{I'}^O}{Z_{I'}(O)}\,\frac{c_I^O}{Z_I(O)}\,\dd W_I^{\widehat C}\,h_\gamma(\widehat C,I).
\]
Use the reverse state $B$ with starts $p_I^{-1}S^C$ and ends $Y$ except that the last label $e$ of $I$ ends at $x$. Define
$h,d,j,l,\mathcal L$ as before Lemma~\ref{lem:fiber}, and let $J$ count near occurrences on $P,P'$ as $J_0$ does on the skeletons.

By Lemma~\ref{lem:fiber} the hypotheses of Lemmas~\ref{lem:loc-survive} and \ref{lem:loc-restore} hold on the nonzero domain. By
Lemma~\ref{lem:hk} the free endpoint kernels factor out of each integral, and their net ratio to the baseline kernels is at most
$e^{C|h|}$. By Proposition~\ref{prop:denoms}(a),(b), the stripped denominators $\bar Z_{I'}(O)$ and $\bar Z_I(O)$ are at least
$Z[l,O]$ and $Z[j,C]$ times $\exp(-C|h|-Cr^{-1/2}J)$. In the numerator retain the internal $\mathcal L$ weight, the $j,l$ group weights in
$C$, the $l$ group weight in $O$ and the $j$ group weight in $\widehat C$. Dropping other weights increases the integral. The $C_j,O_l$
groups are now normalized, and the extra $C_d,\widehat C_d,O_h$ measures are bounded by products of free probability bridges, subject
still to the selection constraints.

No path-dependent constraint must be paid for on every step. In $B$ take $B_l=C_l$ and initially $B_j=\widehat C_j$, which have the
required endpoints by the definition of $d$. Fix $\mathcal L$, $B_l$ and $B_{j\setminus j_n}$. When an original witness exists on this
fiber, allow \emph{every} cut replacement of $B_{j_n},B_d$. By Lemma~\ref{lem:stab}, both original unusable sets are contained in
$S_1(B)$, and outside distance $R_*$ of $P$ (respectively $P'$) the ordinary tests and individual choices in $C$ (respectively
$\widehat C$) coincide exactly with those in $B$. These are precisely the set and choice hypotheses of \cite[(30), Lemma 10.3]{OAIdu}.
For clarity, join cells of $S_1$ at distance up to $K_b=2R_*+10$. Let $b_{\rm tot}$ be the sum of sizes of components coming within
$R_*+2$ of both skeletons. Guess arbitrary bad subsets on those components, and use $S_0$ on the remaining components hit by the relevant
skeleton. The cited combinatorial lemma lists at most $4^{b_{\rm tot}}$ pairs, includes the original paths for every replacement and
bounds $J\le J_0+C(R_*)b_{\rm tot}$. Moreover the joint product of the two far choice weights equals the same product computed in $B$ for
every such replacement, since each far cell is distant from the \emph{opposite} path.

Bound each near choice by $[(1-\varepsilon)n_Q(Y)]^{-1}$, retaining the ordinary count restriction on both paths. On each feasible fiber
factor out the common far product before dropping any remaining constraints. Integrate the normalized extras for a cost at most one.
The missing $B_{j_n}$--$B_l$ pairs and the new $B_d$ paths are now restored by Proposition~\ref{prop:denoms}(c), at cost
$\exp(C|h|+Cr^{-1/2}J)$. The given pair remains on every replacement list, and its far product is constant over these replacement integrals. On infeasible fibers the original
integral is zero. Thus, extending the final nonnegative integral off the cuts, we have the full reverse slab measure times the list
indicator, the far product, the near bounds, the count restriction and $\exp(C|h|+Cr^{-1/2}J)$ with enlarged constants, as in
\cite[(32)]{OAIdu}.

Change variables from $S^C$ to $S^B$ and group by $e$. At fixed baseline the lists no longer depend on other label choices. The far
factors sum to at most one per cell. After pulling out $(1-\varepsilon)^{-J}$, a common ordinary cell costs at most $1+(e^C-1)/n_Q$ by
separating equal from distinct label choices. At the first cell the labels must agree, costing $e^C/n_a$, and at the last one is fixed,
costing $[1+(e^C-1)/n_b]/n_b$. Thus the sum per listed pair is $\le C m^{-2}e^{\kappa_0 J}$, with
$\kappa_0=2\varepsilon+O(m^{-1}+r^{-1/2})$. The now unused $z$ sums to $|b|/V$. Since $m_a m^{-2}|b|/V\le C/N$, summing over $e$ and $x$
yields at most
\[
 C\sum_{a,b\ {\rm admissible}}\mathbb E_{\gamma,\gamma'}e^{\kappa_0 J_0}\int e^{C'b_{\rm tot}}\,\dd\mu_{ab}.
\]
Passing from $Y$ to actual ends changes counts by at most one and only boundedly many isolation flags, by packing around the old and new
site (the flags lost from an isolated set have mutually $r$-separated centers in one $r$-ball). Scores and visitor tests use the same
actual paths. Hence each cell in $S_1$ is defective for large $m$. By Lemma~\ref{lem:loc-transfer}, the mass that a specified $k$-set is
in $S_1$ is at most $CM^{-2}q_{\rm cl}^{k/4}$. Expand the exponential over collections of disjoint qualifying components and then drop
disjointness in the resulting numerical bound. Root connected sets of size $k$ within $R_*+2$ of a skeleton occurrence $z$. At most
$C(K_b)^k$ are possible, and reaching the other skeleton requires $d_\infty(z,\gamma')\le 2(R_*+2)+K_b k$. Thus the integral is at most
$CM^{-2}\exp(\vartheta S_{K_b})$, with $\vartheta\to0$ by the geometric series in $C(K_b)e^{C'}q_{\rm cl}^{1/4}$. For small density
$2\kappa_0\le\alpha$ and $2\vartheta\le\xi(K_b)$. Cauchy--Schwarz and the two skeleton estimates bound each expectation by $C/M^2$,
proving the assertion after summation.
\end{proof}
Lemma~8.1 and the detours of \cite[\S8]{OAIdu} concern only the cell lattice $(\Z/n\Z)^3$ and are used unchanged.

\section{Choice of constants and proof of Theorem~A}\label{sec:assembly}
We assemble the finite-volume estimate and record why every constant is independent of $\rho$, $L$, $N$ and $T$ once the cutoffs below
are fixed. Throughout, $U\in[U_0,\infty]$ for an arbitrary fixed $U_0>0$; all constants may depend on $U_0$ but not on $U$ in this range.

\begin{proof}[Proof of Theorem~A]
The change of measure of \cite[\S9]{OAIdu}, transferred in Section~\ref{sec:paths}, has total mass at least $\upsilon/2$, where
$\upsilon>0$ is the fraction of admissible ordered cell pairs (\cite[\S8.1]{OAIdu}; a statement about $(\Z/n\Z)^3$ only). The second-moment
bound \cite[Proposition~10.1]{OAIdu}, transferred to the lattice as Proposition~\ref{prop:loc-second} in Section~\ref{sec:paths} (denominators,
stability and label sums) with the local inputs of Section~\ref{sec:lattice-local}, gives $\int f^2\,\dd\mu\le C_{U_0}$ with $C_{U_0}$ independent of $\rho,L,N,T$ and $U\ge U_0$. Since $\mu$ has
total mass $q_0=\langle u_0,\gamma^{(1)}u_0\rangle/N$, Cauchy--Schwarz gives
\[
q_0\ \ge\ \frac{\upsilon^2}{4C_{U_0}}=:c_*(U_0)>0 .
\]
The parameters are chosen in the following order.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item Fix the localization multipliers of the upper density estimates and the particle-addition fraction; then $K$ large for the lower
  density estimate, and the occupancy constants $b_-,b_+$ (Section~\ref{sec:loc-occup}). These use the discrete Neumann inverse on
  mean-zero functions and the hole-multiplied insertion, uniformly in $U\ge U_0$.
\item With the small marking constant $\kappa$ of Section~\ref{sec:loc-marks} fixed, fix the macro cutoff $D$, which determines
  $R=D+30$, $A_0=10R$, $A=20R$, $R_*=\lceil1000R\rceil$ and the skeleton constants $\alpha(D)=c_{\rm hit}/(1+R_*)^2$ and
  $\varepsilon(D)=\alpha(D)/20$ of \cite[Lemma~8.1 and the start of \S8.2]{OAIdu}. Take $D$ so large that $Ce^{-cD^2}\le\varepsilon(D)\,b_-/1000$; this is
  possible because $\varepsilon(D)$ decreases only polynomially in $D$. Then fix the long-visitor bin threshold $h_0$, a large dyadic
  constant (Section~\ref{sec:loc-marks}). Enlarge $D$ and $h_0$ further, if needed, so that $\kappa B_h\ge C_1K^2$ in all bins of the
  first two markings (step~(5)).
\item Fix the small absolute score threshold $c_0$ (Lemma~\ref{lem:loc-survive}), then the visitor constant $H$ large
  (Definition~\ref{def:loc-tests}), then $\zeta>0$ small for the isolation tail and for the rejection of dummy anchors that are not
  farther than $r$ from every point of the outer tuple, and finally a large fixed power of two $P$, used both in the waypoint survival
  bound and in the dummy-score rejection; $P$ is taken so large that the score term $CHK^2/(Pc_0)$ is small compared with the
  admissible-pair mass $\upsilon$. All these constants depend only on $U_0$. Since $\zeta$ and $H$ do not depend on each other, this
  order is equivalent to the order $\zeta$, $H$, $P$ used in Section~\ref{sec:lattice-local}.
\item Decrease $\rho_*(U_0)$ to satisfy every small-density restriction: $s\asymp K\rho^{-1/2}$, $m\asymp K^3\rho^{-1/2}$ and
  $r=\zeta\rho^{-1/3}$ tend to infinity, so the variable encounter costs, which contain $r^{-1/2}$ (contact of separated jump-regular
  lattice bridges, Lemma~\ref{lem:loc-survive}) or $m^{-1}$ (coincident choices), tend to zero, while the fixed selection part of
  $\kappa_0=2\varepsilon+O(m^{-1}+r^{-1/2})$ is $2\varepsilon=\alpha/10$; hence $2\kappa_0\le\alpha$ and $2\vartheta(q)\le\xi(K_b)$ in the
  second moment.
\item At each $\rho<\rho_*$ choose $L_0(\rho,U_0)$ for all torus lifts, grids and geometric rejection bounds. For the temperature range
  $0<T\le T_*(\rho)=\rho/\log(1/\rho)$ the slab satisfies $\beta/\delta\ge\log(1/\rho)/(4K^2)\to\infty$; with $D$ and $h_0$ taken large in
  step~(2) and then $\rho$ small, $\kappa\min_hB_h\ge C_1K^2$ with $C_1=\max(16,8C_F+2)$ and $C_F$ the constant of \eqref{eq:loc-upper}; this
  gives both $e^{-\beta g_h/2}\le\rho\,e^{-\kappa B_h}$ and the payment of $w+C\rho$ from $g_h/2$, which is all the local estimates
  require (Section~\ref{sec:lattice-local}).
  No further restriction on $T$ arises.
\end{enumerate}
\emph{Hard core and zero temperature.} The bound holds for every $U\in[U_0,\infty)$ with the same $c_*(U_0)$. At fixed $N$, $L$ and $T$
the Feynman--Kac weights $\Phi^{(U)}$ decrease to $\Phi^{(\infty)}$ as $U\to\infty$ (Proposition~\ref{prop:FK}), so by monotone convergence
the Gibbs state and its one-particle density matrix converge, on the finite-dimensional space, to those of the hard-core model; the lower
bound passes to $U=\infty$. At fixed $N$, $L$ and $U$ the semigroup is positivity improving on the connected configuration graph, so the
bosonic ground state is unique and the normalized Gibbs state converges to its projector as $T\to0$; the bound, uniform over
$0<T\le T_*(\rho)$, survives at $T=0$. (For $U=\infty$ and $N<L^3$, the unlabelled $N$-point configurations of the connected graph $(\Z/L\Z)^3$ are connected under single
nearest-neighbour hops onto empty sites: fix a spanning tree and fill the target set from its leaves inward. This gives positivity
improvement on the bosonic subspace.)
\end{proof}

\section{A lower bound at every cell separation}\label{sec:loc-cellpair}
\begin{theoremAprime}
For each $U_0>0$ there are $K,c,\rho_*>0$ and, for each
$0<\rho<\rho_*$, a volume $L_0(\rho,U_0)$ such that for
$L\ge L_0(\rho,U_0)$,
$\rho/2\le N/L^3\le2\rho$, $U_0\le U\le\infty$ and
$0\le T\le T_*(\rho)$, every two distinct cells $a,b$ of the
rounded grid of Section~\ref{sec:loc-occup} satisfy
\[
 \frac{1}{|a||b|}\sum_{y\in a,\ z\in b}
       \gamma^{(1)}_{N,L,T}(y,z)\ \ge\ c\rho .
\]
\end{theoremAprime}
\begin{proof}
There are two changes to the comparison in Section~\ref{sec:paths}.
First, for the chosen cells take a shortest coordinatewise lift of
their displacement (a fixed one, if some coordinate difference equals
$n/2$, so that two shortest lifts exist) and permute and reflect the axes of the cell
lattice so it is $(w,d_2,d_3)$ with
$1\le w\le\lfloor n/2\rfloor$ and $|d_i|\le w$. The skeleton
construction and both estimates of \cite[Lemma~8.1]{OAIdu} apply
with the same constants. Indeed, the velocity bound and the fresh
dyadic block estimate use only $|d_i|/w\le1$. For the comparisons
with the same-time transverse differences, any two first-coordinate
levels differ by at most $w\le n/2$, so their difference in absolute
value equals their cyclic distance. At the same level the two linear
drifts cancel and the two deviations have absolute values at most
$w/4$ each. Their rounded difference is at most $w/2+1<n/2$ for
large $n$. Thus the no-wrap estimates used in that proof still hold.
When $w=1$ the number of occurrences is bounded directly.
The detour and rejection estimates are already uniform for fixed
endpoints.

Second, use this pair alone in the opening, keeping the original
weights $1/V$ for $x\in a$ and $z\in b$ in the base law.
Conditionally on these cells, geometric rejection is uniformly small.
For any fixed site, the closed probability that some $Y_i$ is within
$r$ is at most $(2r+1)^3 N/V\le C\zeta^3$ by translation invariance.
The score estimate of Lemma~\ref{lem:loc-dummy} holds in each passing
cell separately, by its proof. Thus both isolation and score tests
in the acceptance rule cost a uniformly small probability after the
same choices of cutoffs. The proposed mass is at least
$c|a||b|/V^2\ge c'/M^2$. Its second moment relative to the forward
insertion, with the dummy retained, is at most $C/M^2$: this is the
single-pair estimate before the final sum, since the reverse insertion
has mass and defect estimates with factor $M^{-2}$ and both skeleton
moments are uniform. The target mass is
$(NV)^{-1}\sum_{y\in a,z\in b}\gamma^{(1)}_{N,L,T}(y,z)$
by the restricted one-body trace. Cauchy--Schwarz bounds it below
by $c''/M^2$. Since $|a||b|\asymp V^2/M^2$ this proves the assertion.
The finite-volume limits in Theorem~A give the hard-core and
zero-temperature cases as well.
\end{proof}

\section{Chemical potentials and fields near saturation}\label{sec:field}

The uniformity in the canonical theorem gives a result at an imposed
chemical potential by direct control of the particle-number sum.
Write $T_*(\rho)$ for the upper temperature in Theorem~A.
For $T>0$ let $\langle\cdot\rangle_{\mu,T}$ be the grand-canonical
Gibbs expectation for the Hamiltonian with blocks
$H^U_{j,L}-\mu j$, retaining only $0\le j\le V$ in the hard-core case.
Here $\mathcal N$ is the total number operator and
$\mathcal N_0=V^{-1}\sum_{x,y}a_x^\dagger a_y$ is compressed to the
allowed space in each sector.

\begin{corollary}\label{cor:field}
For each $U_0>0$ there are constants $a,c,C,\mu_*>0$ such that,
for $U_0\le U\le\infty$, $0<\mu<\mu_*$ and $0<T\le T_*(a\mu)$,
all sufficiently large tori at fixed $\mu$ satisfy
\[
 c\mu\le V^{-1}\langle\mathcal N_0\rangle_{\mu,T}
 \le V^{-1}\langle\mathcal N\rangle_{\mu,T}\le C\mu .
\]
For the spin Hamiltonian
$-2\sum_{\langle x,y\rangle}(S_x^xS_y^x+S_x^yS_y^y)-h\sum_x S_x^z$
with unordered nearest-neighbor bonds, the same positive lower bound
holds for $V^{-2}\sum_{x,y}\langle S_x^+ S_y^-\rangle_{h,T}$
when $|h|=6-\mu$.
\end{corollary}

\begin{proof}
Use the notation for free energies of Lemma~\ref{lem:loc-energy}
and put $w_j=\exp((\mu j-F_j)/T)$. For $j\le V$ the normalized
uniform sum of the occupation vectors of all $j$-subsets has zero
interaction energy. Each directed bond contributes a hopping
expectation $j(V-j)/(V(V-1))$, because its source must be occupied
and its target vacant. Hence
\[
 F_j\le 6j-6j(V-j)/(V-1)=6j(j-1)/(V-1).
\]
With $\eta>0$ small and fixed, $j_1=\lfloor\eta\mu V\rfloor$ gives
$w_{j_1}\ge\exp(\eta\mu^2 V/(4T))$ for large $V$.
For $j<a\mu V$, \eqref{eq:loc-entropy} and nonnegativity give
$\mu j-F_j\le(\mu+T)a\mu V+CT(1+VT^{3/2})$.
Choose $0<a<\eta/32$. As $T_*(a\mu)=o(\mu)$, this upper bound
is at most $\eta\mu^2 V/8$ for small $\mu$ and then large $V$,
uniformly in $T$. At $j_2=\lceil b\mu V\rceil$, choose $b$ large
enough that \eqref{eq:loc-lower} with $\rho=b\mu$ gives
$F_{j_2}/j_2\ge2\mu$. Thus $w_j\le e^{-\mu j/T}$ for all
$j\ge j_2$ by monotonicity. These estimates hold also at the hard
core by passage to the limit in the permitted sectors.
Consequently the mass and first moment of the normalized weights
outside $[a\mu V,b\mu V]$ are exponentially small in $V$ at fixed
$\mu$, by a finite sum and a geometric series respectively.

For the remaining sectors apply Theorem~A at the finitely many
densities $2^i a\mu$, $i\ge0$ with $2^i a\le b$.
The intervals from each such density to twice that density cover
$[a\mu,b\mu]$. The temperature ceiling is increasing there.
Decreasing $\mu_*$ and taking the largest of finitely many volume
thresholds proves the claim by summation.
For hard-core bosons the chemical potential shifts the coefficient
of $\sum_x S_x^z$ from $6$ to $6-\mu$, giving $h=\mu-6$.
Spin reversal gives the opposite field. It interchanges the two
orders of the raising and lowering operators, changing the normalized
sum by at most $1/V$ by the commutator relation. Reduce $c$ if needed.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}